\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathcal{P}}
\newcommand{\QQ}{\mathcal{Q}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\DeltaS}{\Delta}
\newcommand{\su}{\operatorname{supp}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ov}{\mathrm{obs}}
\newcommand{\hd}{\mathrm{hid}}
\newcommand{\dc}{\mathrm{dec}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Ec}{\mathcal{E}}

\begin{document}

\title[Minimax risk with an observed state]{Minimax risk with an observed state}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 62C20, 94A13; Secondary 62L10, 68Q45, 60J10}
\keywords{Adversarial hypothesis testing, finite-memory learning, randomized finite-state automata, state observability, asymmetric error trade-off, minimax risk}
\date{January 2, 2027}

\begin{abstract}
A source that knows the true binary hypothesis chooses a sampling law
before each draw from a nonempty closed convex class on a finite alphabet.
It sees past samples. A time-invariant $S$-state detector uses fresh private
randomness and labels its updated state deterministically.
For $S\ge2$, the minimax long-run average error is $(1+\sqrt D)^{-1}$.
For laws $p,q$ from the respective classes, let $C$ be the product of
the least factors in $q\le bp$ and $p\le cq$, allowing different pairs, and let
$\gamma$ be the least product $bc$ for a common pair. Empty minima are infinite.
With past states visible, $D=C\gamma^{S-2}$, taking $\infty^0=1$.
Without state or decision feedback, $D=\gamma^{S-1}$.
We characterize all attainable asymmetric error budgets, including when
the infimum is attained and when a zero-error requirement is impossible
with any finite memory.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Does seeing a detector's memory help a source mislead it? We study this
question when the detector must repeatedly decide between two hypotheses
using a fixed number of states. Whether the detector can use a clock matters.
For two distinct i.i.d.\ laws, a time-varying rule can achieve zero limiting
error with four states \cite[pp.~828, 833]{Cover1969}. Koplowitz's result for
Bernoulli thresholds gives three in the binary case
\cite[p.~44]{Koplowitz1975}. For time-invariant randomized rules, Hellman
and Cover \cite[Theorem~3, (33), p.~772, and Sections~3--4]{HellmanCover1970}
obtained the equal-prior error infimum
$(1+\gamma_{\mathrm{HC}}(p,q)^{(S-1)/2})^{-1}$ for $S\ge2$.
Here $\gamma_{\mathrm{HC}}(p,q)=(\max_x q(x)/p(x))(\max_x p(x)/q(x))$.
Omit jointly null letters and take a positive number over zero to be infinite.

For composite hypotheses the source chooses a distribution at each step
from the true class $\PP$ or $\QQ$. Managoli and Prabhakaran
\cite[Sections~II and~VIII, pp.~3, 16]{ManagoliPrabhakaran2026} distinguish
two experiments with private detector coins. In both the source sees prior
samples. In one it also sees the state history. We interpret the hidden
experiment as excluding all detector feedback, including decisions.

In the state-observed model, Managoli and
Prabhakaran~\cite[Theorem~1, equations~(16)--(17), p.~6]{ManagoliPrabhakaran2026}
introduced two generalized comparison constants $1 \le C \le \gamma \le \infty$
and sandwiched the $S$-state minimax asymptotic error probability between
$(1 + \sqrt{\gamma^{S-1}})^{-1}$ and $(1 + \sqrt{C\gamma^{S-2}})^{-1}$ for all
$S \ge 2$. Because these two bounds differ by at most one state, they already
yield the asymptotic error exponent $\frac{1}{2}\log\gamma$ as $S \to \infty$
\cite[Corollary~1, p.~6]{ManagoliPrabhakaran2026}. A weak least-favourable
pair implies $C=\gamma$, so the bounds agree
\cite[Theorem~2, p.~6]{ManagoliPrabhakaran2026}. At $S=2$ their separate
converse proves the \emph{upper} bound tight even when the bounds differ
\cite[Remark~3 and Theorem~8, pp.~6, 17--18]{ManagoliPrabhakaran2026}.
For $S\ge3$ and $1<C<\gamma<\infty$ the interval left a gap. Their
discussion \cite[Section~VIII, p.~16]{ManagoliPrabhakaran2026} also suggests
that the two models might have different finite-state risks.

We determine both minimax risks for every $S\ge1$ on a finite alphabet
with nonempty closed convex law classes. For $S\ge2$ the observed value
is $(1+\sqrt{C\gamma^{S-2}})^{-1}$ and the hidden value is
$(1+\sqrt{\gamma^{S-1}})^{-1}$. Beyond the symmetric
minimax scalar, we determine the full two-dimensional asymmetric attainable
error budget region $\U_S \subseteq [0,1]^2$ in each experiment, giving its
closure and the exact subset of boundary points attained by an actual
$S$-state detector, including finite-comparison interior trade-off curves,
explicit rational two-state separation, simultaneous zero-error budgets
$(0,0)$, and one-sided zero-error budgets $(0,\beta)$ and $(\alpha,0)$.

\subsection{The two adversarial experiments and feedback regimes}\label{subsec:experiments}

Let $\X$ be a nonempty finite observation alphabet, and let
$\DeltaS(\X) = \{p \in \R_{\ge 0}^{\X} : \sum_{x \in \X} p(x) = 1\}$ denote the
probability simplex on $\X$ with its standard Euclidean topology. Fix two
nonempty closed convex subsets $\PP, \QQ \subseteq \DeltaS(\X)$, corresponding
to hypothesis $h = 0$ ($\PP_0 = \PP$) and hypothesis $h = 1$ ($\PP_1 = \QQ$).

\begin{definition}[Finite-state detector and adversarial feedback models]\label{def:models}
For an integer $S \ge 1$, let $[S] = \{1,\dots,S\}$. A time-invariant
randomized $S$-state \emph{detector} is a tuple $M = ([S], R_0, K, d)$
consisting of a prescribed deterministic initial state $R_0 \in [S]$, a
stochastic transition kernel $K : [S] \times \X \times [S] \to [0,1]$ written
$K(j \mid i, x)$ with $\sum_{j=1}^S K(j \mid i, x) = 1$ for all
$(i,x) \in [S] \times \X$, and a deterministic decision map
$d : [S] \to \{0,1\}$. The hypothesis $h \in \{0,1\}$ and the complete
specification of $M$ (including $[S], R_0, K, d$) are fixed before sampling
begins and are known to the source.

At each step $n \ge 1$, sample generation and memory updating proceed in the
following strict order:
\begin{enumerate}
\item Knowing $h$ and $M$, the source selects a sampling distribution
$p_n \in \PP_h$ using only the history visible in the experiment:
\begin{itemize}
\item In the \emph{observed-state experiment} ($\ov$), the source observes the
past samples $X_1^{n-1} = (X_1,\dots,X_{n-1}) \in \X^{n-1}$ together with the
detector state sequence $R_0^{n-1} = (R_0,R_1,\dots,R_{n-1}) \in [S]^n$
through the state $R_{n-1}$ immediately preceding the $n$-th draw (and hence
also all previous output decisions $d(R_1),\dots,d(R_{n-1})$). An admissible
strategy under hypothesis $h$ is an arbitrary sequence
$A_h = (A_{h,n})_{n \ge 1}$ of maps
$A_{h,n} : \X^{n-1} \times [S]^n \to \PP_h$.
\item In the \emph{hidden-state experiment} ($\hd$), the source observes only
the past sample sequence $X_1^{n-1} \in \X^{n-1}$ and receives \emph{no
feedback from the detector}, neither past realized states $R_1,\dots,R_{n-1}$
nor past output decisions $d(R_1),\dots,d(R_{n-1})$. An admissible strategy
under hypothesis $h$ is an arbitrary sequence $A_h = (A_{h,n})_{n \ge 1}$ of
maps $A_{h,n} : \X^{n-1} \to \PP_h$.
\end{itemize}
\item Conditional on the full past, $X_n$ is drawn from $p_n$.
\item With a fresh private coin independent of the history and current draw,
the detector updates to $R_n$ according to $K(\cdot\mid R_{n-1},X_n)$ and
outputs $d(R_n)$. Neither this coin nor $R_n$ is available when $p_n$ is
chosen.
\end{enumerate}
Let $\mathcal{A}_h^{\ov}$ and $\mathcal{A}_h^{\hd}$ denote the respective
strategy classes under hypothesis $h \in \{0,1\}$. Notice that every map in
$\mathcal{A}_h^{\hd}$ defines a strategy in $\mathcal{A}_h^{\ov}$ by ignoring
$R_1,\dots,R_{n-1}$.
\end{definition}

Allowing the source to use private auxiliary randomness $\Xi$ independent of
both fresh sampling randomness and the detector's coins does not enlarge the set of achievable joint
trajectory distributions in either experiment. In the observed-state
experiment, conditioning on the complete past $(X_1^{n-1}, R_0^{n-1})$ replaces
$P_n(\Xi, X_1^{n-1}, R_0^{n-1})$ by its conditional expectation
$\bar{p}_n(X_1^{n-1}, R_0^{n-1}) \in \PP_h$ (by convexity and closedness of
$\PP_h$), preserving every finite-horizon probability
$\Pr(X_1^N = x_1^N, R_0^N = r_0^N)$ by induction on $N$. In the hidden-state
experiment, because the source receives no detector feedback, the joint law of
$(\Xi, X_1^{n-1}, R_0^{n-1})$ factors as
$\Pr(\Xi \in B, X_1^{n-1} = x_1^{n-1}) \cdot \ind_{\{r_0 = R_0\}}
\prod_{t=1}^{n-1} K(r_t \mid r_{t-1}, x_t)$; hence $\Xi$ and $R_0^{n-1}$ are
conditionally independent given $X_1^{n-1}$, so
$\Pr(X_n = x \mid X_1^{n-1}, R_0^{n-1}) = \E[P_n(\Xi, X_1^{n-1})(x) \mid X_1^{n-1}]$
again reduces to a deterministic map $\bar{p}_n : \X^{n-1} \to \PP_h$ without
changing the joint law of $(X_1^N, R_0^N)_{N \ge 1}$. Choose any admissible law on null histories.

For $\star \in \{\ov, \hd\}$, a detector $M$ on $[S]$, and $h \in \{0,1\}$,
define the worst-case asymptotic time-average error under hypothesis $h$ and
the $S$-state minimax risk by
\begin{equation}\label{eq:risk}
\begin{aligned}
e_h^{\star}(M) &= \sup_{A_h \in \mathcal{A}_h^{\star}}
\limsup_{N \to \infty} \frac{1}{N} \sum_{n=1}^N
\Pr_{h, M, A_h}\{d(R_n) \ne h\}, \\
R_{\star}^*(S) &= \inf_{M} \max\big\{e_0^{\star}(M),\, e_1^{\star}(M)\big\},
\end{aligned}
\end{equation}
where the infimum ranges over all $S$-state detectors $M = ([S], R_0, K, d)$.
Because $A_0$ and $A_1$ vary independently over nonempty sets and affect only
their respective hypotheses, $\max\{e_0^{\star}(M), e_1^{\star}(M)\}$ coincides
with
\[
\sup_{(A_0,A_1)} \max_{h \in \{0,1\}} \limsup_{N \to \infty}
\frac{1}{N} \sum_{n=1}^N \Pr_{h,M,A_h}\{d(R_n) \ne h\},
\]
matching equation~(3) of \cite[p.~3]{ManagoliPrabhakaran2026}. Permuting state
labels shows that fixing $R_0 = 1$ or varying $R_0 \in [S]$ leaves
\eqref{eq:risk} unchanged, and unreachable states are permitted.

To capture asymmetric Neyman--Pearson-type trade-offs between false-alarm and
missed-detection guarantees of a \emph{single} detector against two separate
worst-case adversaries, we define the \emph{attainable error budget region}
\begin{equation}\label{eq:budget-set}
\U_S^{\star} = \Big\{(\alpha,\beta) \in [0,1]^2 : \exists M \text{ on } [S]
\text{ with } e_0^{\star}(M) \le \alpha \text{ and }
e_1^{\star}(M) \le \beta\Big\}
\end{equation}
for $\star \in \{\ov, \hd\}$. By Definition~\ref{def:models},
$e_h^{\hd}(M) \le e_h^{\ov}(M)$ for every $M$, so
$\U_S^{\ov} \subseteq \U_S^{\hd}$ and $R_{\hd}^*(S) \le R_{\ov}^*(S)$. Every
region $\U_S^{\star}$ is upward closed in $[0,1]^2$ and contains the top and
right edges $([0,1] \times \{1\}) \cup (\{1\} \times [0,1])$, attained by the
constant decision maps $d \equiv 0$ and $d \equiv 1$. For $S = 1$ no other
deterministic decision maps exist, so
\begin{equation}\label{eq:one-state}
\U_1^{\ov} = \U_1^{\hd} = ([0,1] \times \{1\}) \cup (\{1\} \times [0,1]),
\qquad R_{\ov}^*(1) = R_{\hd}^*(1) = 1.
\end{equation}

\begin{remark}[Why hidden-state guarantees exclude decision feedback]\label{rem:feedback}
The exclusion of past output decisions $d(R_1),\dots,d(R_{n-1})$ from the
source's view in $\mathcal{A}_h^{\hd}$ is essential. For $S=2$ any
nonconstant $d$ is bijective, so revealing past decisions reveals all past
states, given the known start. Constant maps have the same errors for
every source. Consequently, with \emph{decision feedback} ($\dc$), where
the source sees $(X_1^{n-1},d(R_1),\dots,d(R_{n-1}))$, the risk and region
agree with those for observed states at $S=2$.
In particular, $R_{\dc}^*(2) = R_{\ov}^*(2) = (1+\sqrt{C})^{-1}$ and
$\U_2^{\dc} = \U_2^{\ov}$. Proposition~\ref{prop:two-state-explicit} exhibits
a single two-state detector with rational transition probabilities that
guarantees worst-case error at most $43/120 < (1+\sqrt{3})^{-1}$ against every
adaptive sample-only source ($\hd$), whereas revealing its decisions allows the
source to force error $3/7 > (1+\sqrt{3})^{-1}$. For $S \ge 3$ one has
$R_{\hd}^*(S) \le R_{\dc}^*(S) \le R_{\ov}^*(S)$, and determining the exact
value of $R_{\dc}^*(S)$ when $1 < C < \gamma < \infty$, as well as models with
advance public detector coins or randomized output channels, remains outside
the scope of this paper.
\end{remark}

\subsection{Comparison constants and main results}\label{subsec:results}

Write $q \le b p$ for coordinatewise comparison on $\X$. Minimize over
finite real factors and assign $+\infty$ to an empty minimum.

\begin{definition}[One-sided and paired comparison constants]\label{def:constants}
For nonempty closed convex sets $\PP, \QQ \subseteq \DeltaS(\X)$, define
\begin{equation}\label{eq:comparison}
\begin{aligned}
b_0 &= \min\big\{b \ge 1 : \exists p \in \PP,\ \exists q \in \QQ,\ q \le b p\big\}, \\
c_0 &= \min\big\{c \ge 1 : \exists p \in \PP,\ \exists q \in \QQ,\ p \le c q\big\}, \\
C &= b_0 c_0, \qquad
\gamma = \min\big\{bc : b,c \ge 1,\ \exists p \in \PP,\ \exists q \in \QQ,\ q \le b p,\ p \le c q\big\}.
\end{aligned}
\end{equation}
\end{definition}

Whenever the feasible set in $b_0$, $c_0$, or $\gamma$ is nonempty, the minimum
is attained. Indeed, if $(b_*,c_*,p_*,q_*)$ satisfies $b_*,c_* \ge 1$,
$q_* \le b_* p_*$, and $p_* \le c_* q_*$ with $M = b_* c_* < \infty$, then any
candidate with $bc \le M$ and $b,c \ge 1$ obeys $1 \le b \le M$ and
$1 \le c \le M$, restricting the minimization to a nonempty closed subset of
the compact product $[1,M]^2 \times \PP \times \QQ$ (and similarly for $b_0$
and $c_0$). Because $b_0$ and $c_0$ may use different witness pairs whereas
$\gamma$ requires a single common pair, $1 \le b_0, c_0 \le \infty$ (avoiding
any $0 \cdot \infty$ indeterminacy in $C = b_0 c_0$) and $1 \le C \le \gamma$.
Moreover, $b_0 = 1$ implies $q \le p$ for some $(p,q) \in \PP \times \QQ$, and
summing over $\X$ forces $p = q \in \PP \cap \QQ$; thus
\begin{equation}\label{eq:unit-equiv}
b_0 = 1 \iff c_0 = 1 \iff C = 1 \iff \gamma = 1 \iff \PP \cap \QQ \ne \varnothing,
\end{equation}
while $\gamma < \infty$ holds if and only if some pair
$(p,q) \in \PP \times \QQ$ has $\su(p) = \su(q)$. Lemma~\ref{lem:dual} proves
that $C$ and $\gamma$ in \eqref{eq:comparison} agree identically—including
infinite values—with the functional suprema of
Managoli and Prabhakaran~\cite[Definition~3, equations~(12)--(13), p.~5]{ManagoliPrabhakaran2026}.

\begin{theorem}[Exact minimax risks and closed asymmetric budget regions]\label{thm:risk}
For every integer $S \ge 2$, adopt the conventions $\infty^0 = 1$ and
$(1 + \sqrt{\infty})^{-1} = 0$, and set
\begin{equation}\label{eq:D-constants}
D_{\ov}(S) = C \gamma^{S-2}, \qquad D_{\hd}(S) = \gamma^{S-1}.
\end{equation}
For $\star \in \{\ov, \hd\}$ and $D = D_{\star}(S)$, the $S$-state minimax risk
and the topological closure of $\U_S^{\star}$ in $[0,1]^2$ are given by
\begin{equation}\label{eq:answer}
\begin{aligned}
R_{\star}^*(S) &= \frac{1}{1 + \sqrt{D}}, \\[4pt]
\overline{\U_S^{\star}} &=
\begin{cases}
\big\{(\alpha,\beta) \in [0,1]^2 : (1-\alpha)(1-\beta) \le D \alpha\beta\big\},
  & D < \infty,\\[4pt]
[0,1]^2,
  & D = \infty.
\end{cases}
\end{aligned}
\end{equation}
When $D < \infty$, every pair $(\alpha,\beta) \in [0,1]^2$ satisfying the
strict inequality $(1-\alpha)(1-\beta) < D \alpha\beta$ belongs to
$\U_S^{\star}$. When $D = \infty$, every pair of strictly positive budgets
$(\alpha,\beta) \in (0,1]^2$ belongs to $\U_S^{\star}$. Furthermore, there
exist nonempty sets $\PP^\circ \subseteq \PP$ and $\QQ^\circ \subseteq \QQ$
of size at most three each, independent of $S$, whose convex hulls preserve
$R_{\star}^*(S)$ and $\overline{\U_S^{\star}}$ simultaneously for all $S \ge 1$ and both
$\star \in \{\ov, \hd\}$.
\end{theorem}

In particular, whenever $1 < C < \gamma < \infty$, state observability strictly
increases the minimax risk and strictly shrinks the closed error region at
every memory size $S \ge 2$; when $C < \infty = \gamma$ and $S = 2$,
$R_{\ov}^*(2) = (1+\sqrt{C})^{-1} > 0$ whereas $R_{\hd}^*(2) = 0$.

Our next three theorems determine $\U_S^{\star}$ itself—without taking
closures—at every boundary point of $\overline{\U_S^{\star}}$. First suppose
$D = D_{\star}(S) < \infty$. Because $(0,1)$ and $(1,0)$ (and hence the top and
right edges of $[0,1]^2$) always belong to $\U_S^{\star}$, the only points of
$\overline{\U_S^{\star}}$ whose membership is not settled by
Theorem~\ref{thm:risk} lie on the \emph{open equality curve}
\begin{equation}\label{eq:open-curve}
\begin{aligned}
\Ec_D^{\circ}
&= \big\{(\alpha,\beta) \in (0,1)^2 :
   (1-\alpha)(1-\beta) = D \alpha\beta\big\} \\
&= \left\{\left(\frac{1}{1+t},\, \frac{t}{D+t}\right) : t \in (0,\infty)\right\}.
\end{aligned}
\end{equation}
For nonnegative weight vectors $F, G \in \R_{\ge 0}^{\X}$ with
$\max_{p \in \PP} pF > 0$ and $\max_{q \in \QQ} qG > 0$ (where
$pF = \sum_{x \in \X} p(x) F(x)$), define
\begin{equation}\label{eq:BA-def}
B(F) = \frac{\min_{q \in \QQ} qF}{\max_{p \in \PP} pF}, \qquad
A(G) = \frac{\min_{p \in \PP} pG}{\max_{q \in \QQ} qG}.
\end{equation}
We say that \emph{the two one-sided tests exist} if there exist
$F, G \in \R_{\ge 0}^{\X}$ with $\max_{p \in \PP} pF > 0$ and
$\max_{q \in \QQ} qG > 0$ satisfying
\begin{equation}\label{eq:tests}
B(F) = b_0 \qquad \text{and} \qquad A(G) = c_0.
\end{equation}

\begin{theorem}[Boundary attainment for finite $D$]\label{thm:finite}
Let $S \ge 2$, $\star \in \{\ov, \hd\}$, and suppose $D = D_{\star}(S) < \infty$.
\begin{enumerate}
\item If $D = 1$, then $\Ec_1^{\circ} \subseteq \U_S^{\star}$, so
$\U_S^{\star} = \overline{\U_S^{\star}} =
\{(\alpha,\beta) \in [0,1]^2 : \alpha + \beta \ge 1\}$.
\item If $D > 1$ and $S \ge 3$, then $\Ec_D^{\circ} \cap \U_S^{\star} = \varnothing$
(in particular, no $S$-state minimax detector attains $R_{\star}^*(S)$).
\item If $D > 1$ and $S = 2$, then either $\Ec_D^{\circ} \subseteq \U_2^{\star}$
or $\Ec_D^{\circ} \cap \U_2^{\star} = \varnothing$:
\begin{itemize}
\item in the observed-state experiment ($\star = \ov$, $D = C$, whether
$\gamma < \infty$ or $\gamma = \infty$), $\Ec_C^{\circ} \subseteq \U_2^{\ov}$
if and only if the two one-sided tests in \eqref{eq:tests} exist;
\item in the hidden-state experiment ($\star = \hd$, $D = \gamma$),
$\Ec_{\gamma}^{\circ} \subseteq \U_2^{\hd}$ if and only if the two one-sided
tests in \eqref{eq:tests} exist and $C = \gamma$.
\end{itemize}
\end{enumerate}
Whenever $\Ec_D^{\circ} \cap \U_S^{\star} = \varnothing$, the exact attainable
region is
$\U_S^{\star} = \{(\alpha,\beta) \in [0,1]^2 : (1-\alpha)(1-\beta) < D\alpha\beta\}
\cup \{(0,1), (1,0)\}$. Whenever $\PP$ and $\QQ$ are polytopes and $C < \infty$,
the two one-sided tests in \eqref{eq:tests} always exist
(Proposition~\ref{prop:polytope-tests}), whereas general compact convex classes
can fail \eqref{eq:tests} even with $C = \gamma < \infty$
(Example~\ref{ex:curved-two-state}).
\end{theorem}

When $D = D_{\star}(S) = \infty$ and $S \ge 2$, Theorem~\ref{thm:risk} places
$(0,1]^2 \cup \{(0,1),(1,0)\}$ inside $\U_S^{\star}$, leaving only the origin
$(0,0)$ and the two open coordinate axes $\{0\} \times (0,1)$ and
$(0,1) \times \{0\}$. For any subset $B \subseteq \X$, denote the restricted
law classes and their support unions by
\begin{equation}\label{eq:restricted-supports}
\begin{aligned}
\PP[B] &= \{p \in \PP : \su(p) \subseteq B\}, &
U(B) &= \bigcup_{p \in \PP[B]} \su(p), \\
\QQ[B] &= \{q \in \QQ : \su(q) \subseteq B\}, &
V(B) &= \bigcup_{q \in \QQ[B]} \su(q),
\end{aligned}
\end{equation}
with empty unions equal to $\varnothing$, and set
\begin{equation}\label{eq:UVT}
U = U(\X), \qquad V = V(\X), \qquad T = U \cap V, \qquad
U_1 = U(T), \qquad V_1 = V(T).
\end{equation}
Here $b_0 < \infty$ if and only if $\QQ[T] \ne \varnothing$, and $c_0 < \infty$
if and only if $\PP[T] \ne \varnothing$; hence $C < \infty$ if and only if both
$\PP[T]$ and $\QQ[T]$ are nonempty. Indeed one can average a law per letter
in $U$ to obtain a member of $\PP$ supported on all of $U$, which dominates
every $q\in\QQ[T]$ up to a finite factor. The converse follows from
support inclusion, and exchanging the classes proves the other equivalence.

\begin{theorem}[Simultaneous zero-error budgets in both experiments]\label{thm:zero}
In both the observed-state and hidden-state experiments, the minimum number of
states $S \ge 1$ for which $(0,0) \in \U_S^{\star}$ (that is, some $S$-state
detector achieves $e_0^{\star}(M) = e_1^{\star}(M) = 0$) is identical and is
given by:
\begin{enumerate}
\item $S = 2$ if either $\PP[T] = \varnothing$ or $\QQ[T] = \varnothing$
(equivalently, $C = \infty$); in this case $\U_S^{\ov} = \U_S^{\hd} = [0,1]^2$
for every $S \ge 2$;
\item no finite $S$ (so $(0,0) \notin \U_S^{\star}$ for all $S \ge 1$) if
$\PP[T] \ne \varnothing$, $\QQ[T] \ne \varnothing$, and either
$\QQ[U_1] \ne \varnothing$ or $\PP[V_1] \ne \varnothing$;
\item $S = 4$ in the remaining case ($\PP[T] \ne \varnothing$,
$\QQ[T] \ne \varnothing$, $\QQ[U_1] = \varnothing$, and $\PP[V_1] = \varnothing$);
in this case $(0,0) \notin \U_3^{\star}$ while
$\U_S^{\ov} = \U_S^{\hd} = [0,1]^2$ for every $S \ge 4$.
\end{enumerate}
Whenever $(0,0) \in \U_S^{\star}$, it is already attained by a deterministic
detector ($K(j \mid i, x) \in \{0,1\}$).
\end{theorem}

It remains to classify the open coordinate axes $\{0\} \times (0,1)$ and
$(0,1) \times \{0\}$ when $C < \infty$ (since $C = \infty$ already yields
$\U_S^{\star} = [0,1]^2$ for all $S \ge 2$ by Theorem~\ref{thm:zero}(1)). For
the vertical open axis $(0,\beta)$, define the \emph{rare-observation escape
set} $W \subseteq U$ and its $\PP$-support union $U_*$ by
\begin{equation}\label{eq:W}
W = \big\{x \in U : \forall k \in [0,\infty),\ \exists q \in \QQ,\
q(x) > k\, q(U^c)\big\}, \qquad U_* = U(W),
\end{equation}
where $U^c = \X \setminus U$. For the horizontal open axis $(\alpha,0)$, define
symmetrically
\begin{equation}\label{eq:W-prime}
W' = \big\{x \in V : \forall k \in [0,\infty),\ \exists p \in \PP,\
p(x) > k\, p(V^c)\big\}, \qquad V_* = V(W').
\end{equation}
One always has $V_1 \subseteq W \subseteq T$ and $U_1 \subseteq W' \subseteq T$,
with $W = V_1$ and $W' = U_1$ whenever $\QQ$ and $\PP$ are polytopes.

\begin{theorem}[One-sided zero-error open axes in both experiments]\label{thm:axis}
Assume $C < \infty$. For every $\beta \in (0,1)$, the minimum number of states
$S \ge 1$ for which $(0,\beta) \in \U_S^{\star}$ is independent of both
$\beta \in (0,1)$ and $\star \in \{\ov, \hd\}$, and equals
\begin{equation}\label{eq:axis-min}
S_{\min}(0,\beta) =
\begin{cases}
\infty \text{ (no finite $S$)},
  & \QQ[U_*] \ne \varnothing,\\[3pt]
3,
  & \QQ[U_*] = \varnothing \text{ and }
    \big(\QQ[U_1] = \varnothing \text{ or } U_* = \varnothing\big),\\[3pt]
4,
  & \QQ[U_*] = \varnothing,\ \QQ[U_1] \ne \varnothing,\ \text{and }
    U_* \ne \varnothing.
\end{cases}
\end{equation}
By symmetry, for every $\alpha \in (0,1)$, the minimum number of states
$S_{\min}(\alpha,0)$ for which $(\alpha,0) \in \U_S^{\star}$ is obtained by
replacing $(\QQ, U_1, U_*)$ in \eqref{eq:axis-min} with $(\PP, V_1, V_*)$.
\end{theorem}

Table~\ref{tab:attainable-summary} summarizes how
Theorems~\ref{thm:risk}--\ref{thm:axis} partition every point of $[0,1]^2$ for
every $S \ge 1$ and every pair $(\PP,\QQ)$. Notice two striking asymmetries of
$\U_S^{\star}$ when $C < \infty = \gamma$:
\begin{itemize}
\item At $S=2$, $D_{\ov}(2)=C$ puts $\U_2^{\ov}$ on or above
$\beta=(1-\alpha)/(1+(C-1)\alpha)$, whereas $D_{\hd}(2)=\infty$ gives
$\U_2^{\hd}=(0,1]^2\cup\{(0,1),(1,0)\}$ by
Theorems~\ref{thm:risk}, \ref{thm:zero} and~\ref{thm:axis}.
\item For $S \ge 3$, the two open axes $\{0\} \times (0,1)$ and
$(0,1) \times \{0\}$ can behave completely asymmetrically: Example~\ref{ex:zero-regimes}(2)
exhibits a curved compact convex pair with $C = 4$ and $\gamma = \infty$ for
which $(0,1) \times \{0\} \subseteq \U_3^{\star}$ while
$(\{0\} \times [0,1)) \cap \U_S^{\star} = \varnothing$ for \emph{every} finite
$S \ge 1$.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Complete classification of the attainable asymmetric error region
$\U_S^{\star} \subseteq [0,1]^2$ ($\star \in \{\ov,\hd\}$) with
$D = D_{\star}(S)$ from \eqref{eq:D-constants}. Top and right edges
$\mathcal{T} = ([0,1]\times\{1\}) \cup (\{1\}\times[0,1])$ always belong to
$\U_S^{\star}$.}\label{tab:attainable-summary}
\footnotesize
\begin{tabular}{@{}p{0.27\textwidth}p{0.39\textwidth}p{0.28\textwidth}@{}}
\toprule
Regime & Interior / hyperbola $\Ec_D^{\circ}$ & Budgets with a zero coordinate \\
\midrule
$S = 1$ & None outside $\mathcal{T}$ & $(0,1),(1,0)$ only \\
$S \ge 2,\ D = 1$ & $\alpha + \beta \ge 1$ (all of $\Ec_1^{\circ}$ attained) & $(0,1),(1,0)$ only \\
$S = 2,\ 1 < D < \infty$ & $(1-\alpha)(1-\beta) < D\alpha\beta$; $\Ec_D^{\circ}$ iff \eqref{eq:tests} (and $C=\gamma$ in $\hd$) & $(0,1),(1,0)$ only \\
$S \ge 3,\ 1 < D < \infty$ & $(1-\alpha)(1-\beta) < D\alpha\beta$ ($\Ec_D^{\circ}$ never attained) & $(0,1),(1,0)$ only \\
$S \ge 2,\ C = \infty$ & All of $(0,1]^2$ & All, by a deterministic detector \\
$S = 2,\ C < \infty = \gamma$ ($\hd$) & All of $(0,1]^2$ ($D_{\hd}(2)=\infty$) & $(0,1),(1,0)$ only  \\
$S \ge 3,\ C < \infty = \gamma$ & All of $(0,1]^2$ ($D_{\star}(S)=\infty$) & See Theorem~\ref{thm:zero} for the origin and Theorem~\ref{thm:axis} for the axes \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to prior work}\label{subsec:literature}

Cover~\cite[p.~828]{Cover1969} studied time-varying finite statistics.
Hellman and Cover~\cite{HellmanCover1970} treated randomized time-invariant
rules and then showed how much memory randomization can save
\cite[p.~1075]{HellmanCover1971}. For deterministic Bernoulli testing see
Shubert and Anderson~\cite[pp.~644--647]{ShubertAnderson1973},
Berg, Ordentlich and Shayevitz~\cite[Theorem~1]{BergOrdentlichShayevitz2020}
and their survey \cite[Section~6 of the preprint]{BergOrdentlichShayevitz2024}.
In~\cite{HellmanCover1970}, steady-state
cut balance yields the irreducible ratio step
\cite[Lemma~2, p.~769]{HellmanCover1970}, reducible absorption bounds yield the
general spread bound $\gamma_{\mathrm{HC}}^{S-1}$
\cite[Lemma~3 and Theorems~1--2, pp.~770--771]{HellmanCover1970}, equations
(37) and (75) give the asymmetric operating characteristic
$(1-\alpha)(1-\beta) \le \gamma_{\mathrm{HC}}^{S-1}\alpha\beta$
\cite[pp.~772, 781]{HellmanCover1970}, Theorem~4 proves strict nonattainment
for $S \ge 3$ in the nondegenerate Bayes setting \cite[p.~773]{HellmanCover1970},
and Section~4 treats infinite spread \cite[pp.~776--777]{HellmanCover1970}
(where on a finite alphabet any simple i.i.d.\ pair with
$\gamma_{\mathrm{HC}} = \infty$ attains zero error with $S = 2$ states via an
exclusive-support absorbing state, in sharp contrast to our composite
adversarial phenomena in Theorems~\ref{thm:zero} and~\ref{thm:axis}).
Lakshmanan and Chandrasekaran
\cite[abstract, p.~223]{LakshmananChandrasekaran1979} study minimax
compound testing by finite-state devices and distinguish exact from
approximate achievability. Here the law can change at each draw.

For related testing problems without a memory constraint, see Huber
\cite[p.~1753]{Huber1965} and Huber and Strassen
\cite[p.~251]{HuberStrassen1973} on robust testing, Fu and Shen
\cite[p.~33]{FuShen1996} on arbitrarily varying sources and Brand\~ao,
Harrow, Lee and Peres \cite[Section~1 of the preprint]{BrandaoHarrowLeePeres2020}
on adaptive sampling. Managoli and Prabhakaran~\cite{ManagoliPrabhakaran2026}
discussed the observed-state and
hidden-state private-coin experiments as models~(iii) and~(iv)
\cite[Sections~II and~VIII, pp.~3, 16]{ManagoliPrabhakaran2026}. In the
observed-state model they proved the upper bound
$R_{\ov}^*(S) \le (1+\sqrt{C\gamma^{S-2}})^{-1}$ via limiting state-occupation
measures \cite[Theorem~1, equation~(17), and Section~IV, pp.~6--10]{ManagoliPrabhakaran2026},
the i.i.d.\ bound $R_{\star}^*(S) \ge (1+\sqrt{\gamma^{S-1}})^{-1}$
\cite[Section~V, Lemma~2, pp.~10--13]{ManagoliPrabhakaran2026} using four
minimax interchanges (the extended-real version of Sion's theorem
\cite[Theorem~3.4]{Sion1958} given by Ben-David and Blais
\cite[Theorem~2.11]{BenDavidBlais2023}), the weak
least-favourable collapse $C = \gamma$ \cite[Theorem~2, p.~6]{ManagoliPrabhakaran2026},
the exact observed two-state risk $R_{\ov}^*(2) = (1+\sqrt{C})^{-1}$
\cite[Appendix~A-B, Theorem~8, pp.~17--18]{ManagoliPrabhakaran2026}, and the
three-letter separation example $C = 3 < 4 = \gamma$
\cite[Section~VI-A and Appendix~B, Lemmas~3--4, pp.~13, 18--20]{ManagoliPrabhakaran2026}.
The discussion in Section~VIII~\cite[p.~16]{ManagoliPrabhakaran2026} suggests both a
state-dependent converse in model~(iii) and slower updates in model~(iv).
Our observed converse chooses rows according to the stationary likelihood
ratios they induce. Our hidden construction bounds the sample-conditioned
state distribution by comparison with an auxiliary process. These give
opposite ends of the interval in Theorem~1 of that paper. Varying the
endpoint rates in their Section~IV already yields asymmetric upper
bounds (see equations (20)--(25) and (29)--(35), pp.~7--10).
The corresponding Lean
formalization~\cite{GoogleDeepMind2026MP} already uses an Abel perturbation
for fixed sampling laws. We use a full-support reset and a finite menu
of state-dependent laws before removing that reset.

\section{Methodology}\label{sec:methods}

The private research project was directed by Fereydoun Memarzanjany.
The specific mathematical development, computation and writing involved
the following AI tools. The project records do not establish the full extent of the human contribution or the exact builds of the earlier tools.
\begin{itemize}
\item Research notes attributed to OpenAI Astra developed the observed
converse, a cone argument, the observed closed region, finite-comparison
attainment tests, a curved example, the simultaneous zero criterion and
a deterministic reset enumeration. The notes do not identify an exact
model build.
\item OpenAI Codex (GPT-6.3 Astra) developed the projection argument
in Lemma~\ref{lem:fixed} and the direct-sum proof of Lemma~\ref{lem:reset}.
It supplied the hidden-state construction in Lemma~\ref{lem:hidden},
the repeated-block proof of Theorem~\ref{thm:finite}(3), the word argument
and open-axis criterion of Lemma~\ref{lem:word} and Theorem~\ref{thm:axis},
and exact rational checks. A companion calculation using this model
gave the rational family and a symbolic check of the drift bound in
Proposition~\ref{prop:two-state-explicit}.
\item Google Gemini 4 Carbon consolidated the paper, examined proofs and
references, added the four-letter example in Example~\ref{ex:curved-two-state}
and expanded the finite checks. OpenAI Codex (GPT-6.3 Astra, Max) reviewed
that draft against the supporting literature, computations and related
Lean source. It proposed this revision, correcting the two-state error
calculation, the constants in Example~\ref{ex:zero-regimes}(2), the
description of earlier bounds and the verification notes. It also supplied
the equal-constant comparison in that example.
\end{itemize}
The proofs are mathematical arguments in the text. Section~\ref{sec:checks}
describes the finite checks and the scope of the prior formalization.
The review materials contain the test scripts and logs, separate from
the manuscript source. They use Python~3.12.3 and, for a separate symbolic
check, SymPy~1.12. No external dataset is needed. No public deposit of
the scripts has been established. The project has no Lean proof of
the new results.

\section{The observed-state converse and three-law reduction}\label{sec:converse}

Assume $S \ge 2$ and $D = D_{\ov}(S) = C \gamma^{S-2} < \infty$, and fix an
arbitrary $S$-state detector $M = ([S], R_0, K, d)$. By compactness in
Definition~\ref{def:constants}, we may fix law pairs
$L = (p_L, q_L) \in \PP \times \QQ$ and $H = (p_H, q_H) \in \PP \times \QQ$
satisfying
\begin{equation}\label{eq:LH-witness}
q_L \le b_0 p_L \qquad \text{and} \qquad p_H \le c_0 q_H.
\end{equation}
When $S \ge 3$, finiteness of $D_{\ov}(S)$ implies $\gamma < \infty$, so we may
also fix a common witness pair $M_* = (p_*, q_*) \in \PP \times \QQ$ and reals
$b, c \ge 1$ such that
\begin{equation}\label{eq:Mstar-witness}
q_* \le b p_*, \qquad p_* \le c q_*, \qquad bc = \gamma,
\end{equation}
noting that $b \ge b_0$ and $c \ge c_0$ by~\eqref{eq:comparison}. When $S = 2$
(where $D_{\ov}(2) = C$ may be finite even when $\gamma = \infty$), set
$M_* = L$ purely as a placeholder without imposing any two-sided bound on it.
For any $p \in \DeltaS(\X)$, denote the induced $S \times S$ state-transition
matrix by $K_p(i,j) = \sum_{x \in \X} p(x) K(j \mid i, x)$. Notice that the
three pairs $L, M_*, H$ depend only on $(\PP,\QQ)$ and are independent of $M$.

\subsection{Paired row selection under an auxiliary reset}\label{subsec:row-selection}

Fix a reset rate $\tau \in (0,1)$ and a strictly positive probability row
vector $h \in \DeltaS([S])$ ($h_j > 0$ for all $j \in [S]$). For any stochastic
matrix $P$ on $[S]$, let $P' = (1-\tau) P + \tau \ind h$ be the perturbed
stochastic matrix that resets to $h$ with probability $\tau$ independently of
the current state (where $\ind = (1,\dots,1)^{\mathsf{T}}$). Because
$P'_{ij} \ge \tau h_j > 0$, $P'$ has a unique stationary probability row vector
$\mu$, given explicitly by the convergent Abel series
\begin{equation}\label{eq:abel}
\mu = \tau \sum_{n=0}^{\infty} (1-\tau)^n h P^n.
\end{equation}
Indeed, $\mu \ind = \tau \sum_{n=0}^{\infty} (1-\tau)^n = 1$ and
$\mu P' = (1-\tau)\mu P + \tau h = \mu$, while iterating any solution of
$\tilde{\mu} = (1-\tau)\tilde{\mu} P + \tau h$ forces $\tilde{\mu} = \mu$.
Moreover, $\mu_j \ge \tau h_j > 0$ for every $j \in [S]$, and $\mu$ depends
continuously on $P$ by uniform convergence of \eqref{eq:abel} for fixed $\tau$.

\begin{lemma}[Paired extreme-state row selection]\label{lem:fixed}
Fix $\tau \in (0,1)$ and $h \in \DeltaS([S])$ with full support. There exist
convex-combination weights $(\alpha_i^L, \alpha_i^M, \alpha_i^H) \in \DeltaS([3])$
for each state $i \in [S]$, used identically under both hypotheses to form row
laws
\begin{equation}\label{eq:paired-rows}
p^{(i)} = \alpha_i^L p_L + \alpha_i^M p_* + \alpha_i^H p_H \in \PP, \qquad
q^{(i)} = \alpha_i^L q_L + \alpha_i^M q_* + \alpha_i^H q_H \in \QQ,
\end{equation}
such that the unique stationary laws $\mu, \nu$ of the corresponding reset
matrices $P'_{ij} = (1-\tau)K_{p^{(i)}}(i,j) + \tau h_j$ and
$Q'_{ij} = (1-\tau)K_{q^{(i)}}(i,j) + \tau h_j$, with likelihood ratios
$r_i = \nu_i / \mu_i > 0$, satisfy the following property: unless
$r_1 = \cdots = r_S$, one has $\alpha_i^L > 0$ only if
$r_i = \min_{j \in [S]} r_j$ (with $\alpha_i^L = 1$ if the minimum is unique)
and $\alpha_i^H > 0$ only if $r_i = \max_{j \in [S]} r_j$ (with
$\alpha_i^H = 1$ if the maximum is unique).
\end{lemma}

\begin{proof}
Let $u, v$ range over $\DeltaS([S])$. For each $(u,v) \in \DeltaS([S])^2$ and
state $i \in [S]$, set $m_i = \max(1, u_i + v_i) \in [1,2]$ and assign weights
\[
\alpha_i^L(u,v) = \frac{u_i}{m_i}, \qquad
\alpha_i^H(u,v) = \frac{v_i}{m_i}, \qquad
\alpha_i^M(u,v) = 1 - \frac{u_i + v_i}{m_i} \ge 0.
\]
Through \eqref{eq:paired-rows} and \eqref{eq:abel}, this defines a continuous
map $(u,v) \mapsto r(u,v) \in \R_{>0}^S$. Let $\Pi : \R^S \to \DeltaS([S])$ be
orthogonal Euclidean projection onto the nonempty compact convex simplex
$\DeltaS([S])$. Because $\Pi$ is $1$-Lipschitz, the self-map
\[
\Phi : \DeltaS([S])^2 \longrightarrow \DeltaS([S])^2, \qquad
\Phi(u,v) = \big(\Pi(u - r(u,v)),\, \Pi(v + r(u,v))\big),
\]
is continuous and admits a fixed point $(u,v)$ by Brouwer's fixed-point
theorem. By the variational inequality characterizing orthogonal projection onto
a convex set, $u = \Pi(u - r)$ holds if and only if
$\langle (u - r) - u, w - u \rangle \le 0$ for all $w \in \DeltaS([S])$, that
is, $\langle r, w \rangle \ge \langle r, u \rangle$ for all
$w \in \DeltaS([S])$. Similarly, $v = \Pi(v + r)$ is equivalent to
$\langle r, w \rangle \le \langle r, v \rangle$ for all $w \in \DeltaS([S])$.
Consequently, $u$ is supported on $\operatorname{argmin}_{j \in [S]} r_j$ and
$v$ is supported on $\operatorname{argmax}_{j \in [S]} r_j$.

Suppose now that $r = r(u,v)$ is nonconstant ($\min_j r_j < \max_j r_j$). Then
$\su(u)$ and $\su(v)$ are disjoint, so at every state $i \in [S]$ at least one
of $u_i, v_i$ vanishes; hence $u_i + v_i \le 1$ and $m_i = 1$ for all
$i \in [S]$. Thus $\alpha_i^L = u_i$ and $\alpha_i^H = v_i$. In particular,
$\alpha_i^L > 0$ forces $r_i = \min_j r_j$, $\alpha_i^H > 0$ forces
$r_i = \max_j r_j$, and since $\sum_i u_i = \sum_i v_i = 1$, a unique minimum
carries $\alpha_i^L = u_i = 1$ while a unique maximum carries
$\alpha_i^H = v_i = 1$.
\end{proof}

Let $P', Q'$ and $\mu, \nu, r$ be given by Lemma~\ref{lem:fixed}. If $r$ is
constant, then $\max_i r_i / \min_i r_i = 1 \le D$. Suppose $r$ takes $k \ge 2$
distinct values $\rho_1 < \rho_2 < \cdots < \rho_k$ with nonempty level sets
$I_1,\dots,I_k$ partitioning $[S]$. Fix any cut $t \in \{1,\dots,k-1\}$ between
consecutive distinct levels, setting $I = I_1 \cup \cdots \cup I_t$ and
$J = I_{t+1} \cup \cdots \cup I_k$. Every $i \in I$ has $r_i \le \rho_t < \rho_k$,
so $\alpha_i^H = 0$, while every $i \in J$ has $r_i \ge \rho_{t+1} > \rho_1$, so
$\alpha_i^L = 0$. Moreover, if $|I| = 1$, then $t = 1$ and $I$ is the unique
global minimum of $r$, so $\alpha_i^L = 1$ on $I$; symmetrically, if $|J| = 1$,
then $J$ is the unique global maximum of $r$, so $\alpha_i^H = 1$ on $J$.
Because $b \ge b_0 \ge 1$ and $c \ge c_0 \ge 1$ when $S \ge 3$ (and only
$|I| = |J| = 1$ occurs when $S = 2$ and $k = 2$), linearity of $p \mapsto K_p$
and the common positive reset $\tau h_j$ yield the entrywise row bounds
\begin{equation}\label{eq:row-cut-bounds}
Q'_{ij} \le B P'_{ij} \quad (i \in I,\ j \in [S]), \qquad
P'_{ij} \le A Q'_{ij} \quad (i \in J,\ j \in [S]),
\end{equation}
where
\begin{equation}\label{eq:BA-cut}
B = \begin{cases} b_0, & |I| = 1,\\ b, & |I| > 1, \end{cases}
\qquad
A = \begin{cases} c_0, & |J| = 1,\\ c, & |J| > 1. \end{cases}
\end{equation}
Stationarity $\mu P' = \mu$ equates the opposing $\mu$-flows across $(I,J)$:
\[
F := \sum_{i \in I} \sum_{j \in J} \mu_i P'_{ij}
   = \sum_{i \in J} \sum_{j \in I} \mu_i P'_{ij} > 0.
\]
Using $\nu_i = r_i \mu_i$, $\nu Q' = \nu$, and \eqref{eq:row-cut-bounds}, the
$\nu$-flow from $I$ to $J$ is at most $(\max_{i \in I} r_i) B F = \rho_t B F$,
while the equal reverse $\nu$-flow from $J$ to $I$ is at least
$(\min_{i \in J} r_i) A^{-1} F = \rho_{t+1} A^{-1} F$. Dividing by $F > 0$ gives
\begin{equation}\label{eq:cuts}
\frac{\min_{j \in J} r_j}{\max_{i \in I} r_i} = \frac{\rho_{t+1}}{\rho_t} \le BA,
\qquad
\frac{\max_{i \in [S]} r_i}{\min_{i \in [S]} r_i} \le D_{\ov}(S).
\end{equation}
Indeed, multiplying $\rho_{t+1}/\rho_t \le BA$ over $t = 1,\dots,k-1$ yields
$b_0 c_0 = C$ when $S = k = 2$, yields $(b_0 c)(bc)^{S-3}(b c_0) = C\gamma^{S-2}$
when $S = k \ge 3$, and when $2 \le k \le S-1$ (at least one tie, so $S \ge 3$)
involves at most $S - 2$ factors each bounded by $bc = \gamma$, giving
$\rho_k/\rho_1 \le \gamma^{S-2} \le C\gamma^{S-2}$.

Let $E_h = \{i \in [S] : d(i) = h\}$ for $h \in \{0,1\}$, and set $a = \mu(E_1)$
and $b' = \nu(E_0)$ for the stationary errors of the reset chains. If either
$E_0$ or $E_1$ is empty, one of $a, b'$ equals $1$, so
$(1-a)(1-b') = 0 \le D_{\ov}(S) a b'$. Otherwise $\mu(E_h) > 0$ and
$\nu(E_h) > 0$ for both $h \in \{0,1\}$, and because $\nu(E_h)/\mu(E_h)$ is a
convex combination of $\{r_i : i \in E_h\}$, \eqref{eq:cuts} implies
\begin{equation}\label{eq:odds}
\frac{(1-a)(1-b')}{a b'}
= \frac{\nu(E_1)/\mu(E_1)}{\nu(E_0)/\mu(E_0)}
\le \frac{\max_{i \in [S]} r_i}{\min_{i \in [S]} r_i}
\le D_{\ov}(S).
\end{equation}

\subsection{Removing the auxiliary reset via finite pure menus}\label{subsec:reset-removal}

Sending $\tau \downarrow 0$ directly inside $\mu$ and $\nu$ for varying mixture
policies could fail on reducible or periodic detectors, where stationary
measures can jump discontinuously and $h$ can illuminate states unreachable from
$R_0$. We avoid any continuity assumption on stationary laws by dominating each
discounted mixture by a pure stationary policy from the finite three-law menu
\emph{before} sending $\tau \downarrow 0$.

\begin{lemma}[Bellman pure-menu domination and reset removal]\label{lem:reset}
Choose full-support probability vectors $h_{\tau} \in \DeltaS([S])$ such that
$\|h_{\tau} - \delta_{R_0}\|_1 \to 0$ as $\tau \downarrow 0$. For each
hypothesis $h \in \{0,1\}$, let $\mathcal{M}_h$ be the finite set (of size at
most $3^S$) of stochastic matrices whose $i$-th row belongs to
$\{K_{p_L}(i,\cdot), K_{p_*}(i,\cdot), K_{p_H}(i,\cdot)\}$ when $h = 0$ and to
$\{K_{q_L}(i,\cdot), K_{q_*}(i,\cdot), K_{q_H}(i,\cdot)\}$ when $h = 1$. Then
any subsequential limit as $\tau \downarrow 0$ of the selected reset error
$a(\tau) = \mu_{\tau}(E_1)$ under $h = 0$ (respectively,
$b'(\tau) = \nu_{\tau}(E_0)$ under $h = 1$) is bounded above by the maximum,
over $T\in\mathcal M_h$, of the
unreset Ces\`aro error $\lim_{N\to\infty} N^{-1}\sum_{n=1}^N
\delta_{R_0}T^n e^{(h)}$, where $e_i^{(h)}=\ind_{\{d(i)\ne h\}}$.
\end{lemma}

\begin{proof}
Fix $h = 0$ (the proof for $h = 1$ is identical; the two maximizations are
performed separately because $A_0$ and $A_1$ are independent in
\eqref{eq:risk}) and write $e = e^{(0)} \in [0,1]^S$ as a column vector. For
the unreset mixture matrix $P = P(\tau)$ selected by Lemma~\ref{lem:fixed}, the
column vector $v = \tau \sum_{n=0}^{\infty} (1-\tau)^n P^n e \in [0,1]^S$
satisfies $a(\tau) = h_{\tau} v$ and $v = \tau e + (1-\tau) P v$. Because row
$i$ of $P$ is a convex combination of $\{K_{p_L}(i,\cdot), K_{p_*}(i,\cdot),
K_{p_H}(i,\cdot)\}$, we may pick at each state $i \in [S]$ one pure menu row
maximizing its inner product with $v$, forming a pure matrix
$P_0 \in \mathcal{M}_0$ with $P v \le P_0 v$ coordinatewise. Then
$v \le \tau e + (1-\tau) P_0 v$, and iterating the monotone operator
$w \mapsto \tau e + (1-\tau) P_0 w$ yields
\[
v \le v_{P_0}(\tau) := \tau \sum_{n=0}^{\infty} (1-\tau)^n P_0^n e,
\]
whence
\[
a(\tau) = h_{\tau} v \le \max_{P_0 \in \mathcal{M}_0} h_{\tau} v_{P_0}(\tau)
\le \|h_{\tau} - \delta_{R_0}\|_1 + \max_{P_0 \in \mathcal{M}_0}
\delta_{R_0} v_{P_0}(\tau).
\]

Now fix a single stochastic matrix $T \in \mathcal{M}_0$. We claim that
$\ker(I - T) \cap \operatorname{im}(I - T) = \{0\}$ in $\R^S$. Indeed, if
$y = (I - T)x$ satisfies $Ty = y$, then for every integer $m \ge 1$,
$m y = \sum_{n=0}^{m-1} T^n (I - T)x = x - T^m x$, so
$m \|y\|_{\infty} \le 2 \|x\|_{\infty}$ since $T$ is stochastic, forcing
$y = 0$. By dimension counting, $\R^S = \ker(I - T) \oplus \operatorname{im}(I - T)$.
Decompose $e = e_{\mathrm{fix}} + (I - T)x$ with $T e_{\mathrm{fix}} = e_{\mathrm{fix}}$.
For the Abel average,
\[
v_T(\tau) = \tau \sum_{n=0}^{\infty} (1-\tau)^n T^n e
= e_{\mathrm{fix}} + \tau \Big(x - \tau \sum_{n=1}^{\infty} (1-\tau)^{n-1} T^n x\Big),
\]
so $\|v_T(\tau) - e_{\mathrm{fix}}\|_{\infty} \le 2 \tau \|x\|_{\infty} \to 0$
as $\tau \downarrow 0$. For the unreset Ces\`aro average starting at $n = 1$
(evaluating $d$ on the updated state $R_n$),
\[
\frac{1}{N} \sum_{n=1}^N T^n e
= e_{\mathrm{fix}} + \frac{1}{N}(T - T^{N+1})x \longrightarrow e_{\mathrm{fix}}
\qquad (N \to \infty),
\]
valid even when $T$ is reducible or periodic. Because $\mathcal{M}_0$ is
finite, the maximum over $T \in \mathcal{M}_0$ commutes with the limit
$\tau \downarrow 0$, giving
\[
\limsup_{\tau \downarrow 0} a(\tau)
\le \max_{P_0 \in \mathcal{M}_0} \delta_{R_0} e_{\mathrm{fix}}(P_0)
= \max_{P_0 \in \mathcal{M}_0} \lim_{N \to \infty} \frac{1}{N} \sum_{n=1}^N
\big(\delta_{R_0} P_0^n e\big). \qedhere
\]
\end{proof}

\begin{proof}[Converse part of Theorem~\ref{thm:risk}]
Suppose first $\star = \ov$ and $D = D_{\ov}(S) < \infty$. Every pure matrix
$P_0 \in \mathcal{M}_0$ (respectively, $Q_0 \in \mathcal{M}_1$) is realized by
the stationary observed-state strategy that chooses the designated row law as a
function of $R_{n-1}$, so its Ces\`aro error from $R_0$ is at most
$e_0^{\ov}(M)$ (respectively, $e_1^{\ov}(M)$). Choose a sequence
$\tau_k \downarrow 0$ along which $(a(\tau_k), b'(\tau_k)) \to (\bar{a}, \bar{b}')$.
By \eqref{eq:odds} and Lemma~\ref{lem:reset}, $(\bar{a}, \bar{b}')$ satisfies
$(1-\bar{a})(1-\bar{b}') \le D \bar{a}\bar{b}'$ as well as
$\bar{a} \le e_0^{\ov}(M)$ and $\bar{b}' \le e_1^{\ov}(M)$. Because
$\phi(\alpha,\beta) = (1-\alpha)(1-\beta) - D\alpha\beta$ satisfies
$\partial_{\alpha}\phi = -1 - (D-1)\beta < 0$ and
$\partial_{\beta}\phi = -1 - (D-1)\alpha < 0$ throughout $[0,1]^2$ for $D \ge 1$,
monotonicity implies $(1 - e_0^{\ov}(M))(1 - e_1^{\ov}(M)) \le D e_0^{\ov}(M) e_1^{\ov}(M)$,
and hence every $(\alpha,\beta) \in \U_S^{\ov}$ (and therefore every
$(\alpha,\beta) \in \overline{\U_S^{\ov}}$) satisfies
$(1-\alpha)(1-\beta) \le D\alpha\beta$.

For the hidden-state converse ($\star = \hd$) when
$D = D_{\hd}(S) = \gamma^{S-1} < \infty$, restrict $(\PP,\QQ)$ to the singleton
classes $(\{p_*\}, \{q_*\})$ for a common witness pair attaining $\gamma$ in
\eqref{eq:Mstar-witness}. On singletons, $L = M_* = H = (p_*, q_*)$, the pure
menu policies are the memoryless i.i.d.\ strategies $p_n \equiv p_*$ and
$q_n \equiv q_*$ belonging to $\mathcal{A}_0^{\hd}$ and $\mathcal{A}_1^{\hd}$,
and the observed bound just proved yields
$(1 - e_0^{\hd}(M))(1 - e_1^{\hd}(M)) \le \gamma^{S-1} e_0^{\hd}(M) e_1^{\hd}(M)$.
In both models, setting $\alpha = \beta = R$ in $(1-\alpha)(1-\beta) \le D\alpha\beta$
yields $R_{\star}^*(S) \ge (1+\sqrt{D})^{-1}$. When $D = \infty$, the lower bound
$R_{\star}^*(S) \ge 0$ and inclusion $\overline{\U_S^{\star}} \subseteq [0,1]^2$
are automatic.
\end{proof}

\begin{proposition}[Universal three-law menu reduction]\label{prop:three-law}
For any nonempty closed convex sets $\PP, \QQ \subseteq \DeltaS(\X)$, form
subsets $\PP^\circ \subseteq \PP$ and $\QQ^\circ \subseteq \QQ$ of cardinality at most
three by retaining the witness pairs $L, H, M_*$ for whichever of $b_0, c_0, \gamma$
are finite, and inserting one arbitrary law into $\PP^\circ$ or $\QQ^\circ$ whenever the corresponding set is empty.
Then replacing $(\PP,\QQ)$ by $(\co(\PP^\circ), \co(\QQ^\circ))$ leaves $b_0, c_0, C, \gamma$
unchanged and therefore preserves $R_{\star}^*(S)$ and $\overline{\U_S^{\star}}$
for every $S \ge 1$ and both $\star \in \{\ov, \hd\}$. Boundary attainment in
$\U_S^{\star}$, however, need not be preserved.
\end{proposition}

\begin{proof}
Because $\co(\PP^\circ) \subseteq \PP$ and $\co(\QQ^\circ) \subseteq \QQ$, the
comparison minima in \eqref{eq:comparison} for $(\co(\PP^\circ), \co(\QQ^\circ))$ are at
least those for $(\PP,\QQ)$, while retention of every finite witness ensures
equality. The converse proof above uses only pure stationary choices from
$\PP^\circ$ and $\QQ^\circ$, and the achievability constructions of
Section~\ref{sec:achievability} work against the full classes $(\PP,\QQ)$. To
see that attainment can change, take the curved pairs $(\PP,\QQ)$ of
Example~\ref{ex:curved-two-state}: in the four-letter variant there,
$C = \gamma = 4$ is witnessed by a single pair $(p, q_0)$, so
$\co(\PP^\circ) = \{p\}$ and $\co(\QQ^\circ) = \{q_0\}$ are singletons attaining
$\Ec_4^{\circ}$ at $S = 2$ in both models by Theorem~\ref{thm:finite}(3),
whereas the original pair $(\PP,\QQ)$ attains no point of $\Ec_4^{\circ}$ in
either model.
\end{proof}

\section{Cone duality and achievability in both experiments}\label{sec:achievability}

\subsection{Separating weights without four minimax interchanges}\label{subsec:duality}

For strictly positive vectors $F, G, f, g \in \R_{>0}^{\X}$, retain $B(F)$ and
$A(G)$ from \eqref{eq:BA-def} and set
\begin{equation}\label{eq:d0d1-def}
d_0(f,g) = \min_{p \in \PP} \frac{pg}{pf}, \qquad
d_1(f,g) = \min_{q \in \QQ} \frac{qf}{qg}.
\end{equation}

\begin{lemma}[Hyperplane and cone duality for $b_0, c_0, \gamma$]\label{lem:dual}
As $F, G, f, g$ range over $\R_{>0}^{\X}$,
\begin{equation}\label{eq:dual-suprema}
\sup_{F > 0} B(F) = b_0, \qquad
\sup_{G > 0} A(G) = c_0, \qquad
\sup_{f,g > 0} d_0(f,g)\, d_1(f,g) = \gamma.
\end{equation}
Consequently, $C$ and $\gamma$ in Definition~\ref{def:constants} coincide in
$[1,\infty]$ with the suprema in
\cite[Definition~3, equations~(12)--(13), and Lemma~2, pp.~5, 10]{ManagoliPrabhakaran2026}.
\end{lemma}

\begin{proof}
Upper bounds follow directly from the witness inequalities. If $b_0 < \infty$ is
witnessed by $q_L \le b_0 p_L$, then $B(F) \le q_L F / p_L F \le b_0$ for every
$F > 0$; similarly $A(G) \le c_0$ when $c_0 < \infty$. If $\gamma < \infty$ is
witnessed by $q_* \le b p_*$ and $p_* \le c q_*$ with $bc = \gamma$, then
\[
d_0(f,g)\, d_1(f,g) \le \frac{p_* g}{p_* f} \cdot \frac{q_* f}{q_* g}
= \frac{q_* f}{p_* f} \cdot \frac{p_* g}{q_* g} \le bc = \gamma.
\]
The same upper bounds $C$ and $\gamma$ hold for arbitrary nonnegative functions
$f_+, f_- : \X \to [0,1]$ in the objectives of
\cite[Definition~3, (12)--(13)]{ManagoliPrabhakaran2026} under their convention
$0/0 = 0$: evaluating at $(p_H, p_L, q_L, q_H)$ when $C < \infty$ gives
$(q_L f_+)(p_H f_-) \le C (q_H f_-)(p_L f_+)$, so vanishing of the denominator
forces vanishing of the numerator and yields $0/0 = 0 \le C$ (and similarly at
$(p_*, q_*)$ when $\gamma < \infty$). Conversely, any $F, G > 0$ or $f, g > 0$
may be rescaled into $(0, 1/2]^{\X}$ so that $f_+ + f_- \le 1$, factoring those
objectives as $B(F)A(G)$ and $d_0(f,g)d_1(f,g)$ (using $G = \ind$, $A(\ind) = 1$
when $b_0 = \infty$, or $F = \ind$, $B(\ind) = 1$ when $c_0 = \infty$).

For the lower bounds, constant vectors give $B(\ind) = A(\ind) = 1$ as well as
$d_0(\ind,\ind)d_1(\ind,\ind) = 1$.
Take any finite real $t$ with $1 \le t < b_0$ (including arbitrary $t \ge 1$ if
$b_0 = \infty$). The set $\mathcal{C}_t = t\PP - \R_{\ge 0}^{\X}$ is convex,
closed by compactness of $\PP$, and disjoint from the compact convex set $\QQ$
by $t < b_0$. Strict hyperplane separation yields $F_0 \in \R^{\X}$ and
$s \in \R$ such that $q F_0 > s \ge y F_0$ for all $q \in \QQ$ and
$y \in \mathcal{C}_t$. Downward unboundedness of $\mathcal{C}_t$ forces
$F_0 \ge 0$, and $y = t p \in \mathcal{C}_t$ gives
$\min_{q \in \QQ} q F_0 > t \max_{p \in \PP} p F_0$. Setting
$F = F_0 + \epsilon \ind \in \R_{>0}^{\X}$ for sufficiently small $\epsilon > 0$
preserves strictness and yields $B(F) > t$. Interchanging $\PP$ and $\QQ$ gives
$\sup_{G > 0} A(G) \ge c_0$.

Finally, take any finite real $t$ with $1 \le t < \gamma$, write
$\cone(\PP) = \{\lambda p : \lambda \ge 0,\ p \in \PP\}$, and consider
\[
\mathcal{K}_t = \big\{y \in \R^{\X} : \exists r \in \cone(\PP),\ r \le y \le t r\big\}.
\]
The set $\mathcal{K}_t$ is a convex cone. To check closedness, if
$y^{(m)} \to y$ with $\lambda_m p^{(m)} \le y^{(m)} \le t \lambda_m p^{(m)}$,
summing over $\X$ bounds $0 \le \lambda_m \le \sum_{x \in \X} y^{(m)}(x)$, so a
convergent subsequence of $(\lambda_m, p^{(m)})$ places $y$ in $\mathcal{K}_t$.
Moreover, $\QQ \cap \mathcal{K}_t = \varnothing$: if
$\lambda p \le q \le t \lambda p$ for some $q \in \QQ$, summing over $\X$ gives
$1/t \le \lambda \le 1$, so $b' = t\lambda \ge 1$ and $c' = 1/\lambda \ge 1$
would satisfy $q \le b' p$, $p \le c' q$, and $b' c' = t < \gamma$. Strict
hyperplane separation of compact convex $\QQ$ from the closed convex cone
$\mathcal{K}_t$ yields $w \in \R^{\X}$ with $\min_{q \in \QQ} q w =: \eta_1 > 0$
and $y w \le 0$ for all $y \in \mathcal{K}_t$. Write $w = f_0 - g_0$ with
$f_0 = \max(w,0) \ge 0$ and $g_0 = \max(-w,0) \ge 0$. For each $p \in \PP$, the
vector $y^*(x) = t p(x)$ if $w(x) > 0$ and $y^*(x) = p(x)$ if $w(x) \le 0$ lies
in $\mathcal{K}_t$ and satisfies $0 \ge y^* w = t(p f_0) - p g_0$. Setting
$f = f_0 + \epsilon \ind > 0$ and $g = g_0 + t \epsilon \ind > 0$ gives
$p g \ge t(p f)$ for all $p \in \PP$, while for
$0 < \epsilon < \eta_1 / (2(t+1))$ one has
$q f - q g = q w - (t-1)\epsilon \ge \eta_1 / 2 > 0$ for all $q \in \QQ$. Thus
$d_0(f,g) \ge t$ and $d_1(f,g) > 1$, so $d_0(f,g)d_1(f,g) > t$.
\end{proof}

\subsection{Observed-state path construction}\label{subsec:obs-achievability}

We record the occupation-measure stationarity lemma of
\cite[Section~IV, equations~(29)--(33), pp.~8--9]{ManagoliPrabhakaran2026} in a
general form that we will also apply to reducible detectors with absorbing
states in Section~\ref{sec:zero}.

\begin{lemma}[Subsequential occupation stationarity]\label{lem:occupation}
Fix any detector $M = ([S], R_0, K, d)$, hypothesis $h \in \{0,1\}$, and
strategy $A_h \in \mathcal{A}_h^{\ov}$. Let
$\mu_N(i) = N^{-1} \sum_{n=1}^N \Pr_{h,M,A_h}(R_{n-1} = i)$ for $N \ge 1$. Then
every subsequential limit $\mu \in \DeltaS([S])$ of $(\mu_N)_{N \ge 1}$ satisfies
$\mu T = \mu$ for a stochastic matrix $T(i,j) = K_{\bar{p}_i}(i,j)$ with one
admissible row law $\bar{p}_i \in \PP_h$ per state $i \in [S]$ (which may depend
on the subsequence), and along the same subsequence
$N^{-1} \sum_{n=1}^N \Pr_{h,M,A_h}(R_n = i) \to \mu(i)$ for all $i \in [S]$.
\end{lemma}

\begin{proof}
At time $N$, for each $i \in [S]$ with $\mu_N(i) > 0$, define
\[
\bar{p}_{i,N} = \frac{1}{N \mu_N(i)} \sum_{n=1}^N
\E_{h,M,A_h}\big[\ind_{\{R_{n-1} = i\}}\, p_n\big] \in \PP_h,
\]
which belongs to $\PP_h$ because $\PP_h$ is closed and convex and the weights
$\Pr(R_{n-1} = i) / (N \mu_N(i))$ sum to $1$; if $\mu_N(i) = 0$, pick an
arbitrary fixed law in $\PP_h$. Conditioning step $n$ on $(X_1^{n-1}, R_0^{n-1})$
shows that
\begin{align*}
\sum_{i=1}^S \mu_N(i) K_{\bar{p}_{i,N}}(i,j)
&= \frac{1}{N} \sum_{n=1}^N \Pr_{h,M,A_h}(R_n = j) \\
&= \mu_N(j) + \frac{\Pr(R_N = j) - \Pr(R_0 = j)}{N}.
\end{align*}
Extracting a further subsequence along which $(\bar{p}_{i,N})_{i \in [S]}$
converges in the compact set $\PP_h^S$ to $(\bar{p}_i)_{i \in [S]}$ yields both
claims.
\end{proof}

Fix $S \ge 2$ and strictly positive vectors $F, G, f, g \in \R_{>0}^{\X}$ scaled
so that $f(x) + g(x) \le 1$ for all $x \in \X$. Fix $\kappa > 0$ and choose
$\delta > 0$ small enough that $\delta F(x) \le 1$ and
$\delta \kappa G(x) \le 1$ for all $x \in \X$. Following
\cite[Section~IV, Figure~1, p.~7]{ManagoliPrabhakaran2026}, consider the
nearest-neighbour path detector $M$ on $[S]$ with $R_0 = 1$ and output
$d(S) = 1$, $d(i) = 0$ for $1 \le i \le S - 1$: on input $x \in \X$, state $1$
moves to $2$ with probability $\delta F(x)$, interior states $2 \le i \le S - 1$
(if $S \ge 3$) move to $i + 1$ with probability $f(x)$ and to $i - 1$ with
probability $g(x)$, state $S$ moves to $S - 1$ with probability
$\delta \kappa G(x)$, and all remaining probability stays at the current state.

Put $u_0 = (\min_{p \in \PP} pG) / (\max_{p \in \PP} pF)$ and
$u_1 = (\min_{q \in \QQ} qF) / (\max_{q \in \QQ} qG)$, so
$u_0 u_1 = B(F) A(G)$. For any strategy under $h = 0$ or $h = 1$, every
subsequential occupation limit $\mu_0$ or $\mu_1$ from
Lemma~\ref{lem:occupation} is stationary for strictly positive nearest-neighbour
rates under some row laws $(\bar{p}_i)$ or $(\bar{q}_i)$, so detailed balance
across each edge $(i, i+1)$ holds and all $\mu_h(i)$ are positive. Multiplying
adjacent ratios pairs the two transitions at each interior state $2 \le i \le S-1$
under its \emph{same} row law $\bar{p}_i$ or $\bar{q}_i$, cancelling $\delta$
between the two end edges:
\begin{equation}\label{eq:path}
\frac{\mu_0(1)}{\mu_0(S)}
= \kappa \frac{\bar{p}_S G}{\bar{p}_1 F} \prod_{i=2}^{S-1} \frac{\bar{p}_i g}{\bar{p}_i f}
\ge \kappa u_0\, d_0(f,g)^{S-2},
\qquad
\frac{\mu_1(S)}{\mu_1(1)}
\ge \frac{u_1\, d_1(f,g)^{S-2}}{\kappa}.
\end{equation}
Moreover, when $S \ge 3$, $\mu_h(2)/\mu_h(1) \le \delta \|F\|_{\infty} / \min_x g(x) = O(\delta)$
and each subsequent ratio $\mu_h(i+1)/\mu_h(i)$ for $2 \le i \le S - 2$ is
bounded uniformly by $\|f\|_{\infty} / \min_x g(x)$, so
$\sum_{i=2}^{S-1} \mu_h(i) = O(\delta)$ uniformly over all strategies (and this
interior sum is identically zero when $S = 2$). Setting
$D' = B(F)A(G)(d_0(f,g)d_1(f,g))^{S-2}$ (with the $d_0 d_1$ factor omitted when
$S = 2$) and choosing $\kappa = t / (u_0 d_0(f,g)^{S-2})$ for any desired
$t > 0$, fix a strategy for each hypothesis. Apply \eqref{eq:path} along a
subsequence realizing each strategy's limsup, extracting convergent
occupations. The estimates are uniform, so taking the two suprema gives
\begin{equation}\label{eq:param}
e_0^{\ov}(M) \le \frac{1}{1 + t} + O(\delta), \qquad
e_1^{\ov}(M) \le \frac{t}{D' + t} + O(\delta),
\end{equation}
with the $O(\delta)$ term uniform over all strategies in $\mathcal{A}_0^{\ov}$
and $\mathcal{A}_1^{\ov}$.

\subsection{Hidden-state lazy path construction and quadratic drift}\label{subsec:hid-achievability}

The observed construction remains admissible against a sample-only
source. To approach the sharper bound with $\gamma^{S-1}$, we use the
same positive weights $(f,g)$ throughout the path and slow every update
by a factor $\eta$. The quadratic estimate below gives concentration of a
comparison process and one-sided bounds for the actual detector.

Fix $S \ge 2$, strictly positive vectors $f, g \in \R_{>0}^{\X}$, and parameters
$\delta, \kappa > 0$. Let $A_+$ be the $S \times S$ generator matrix of
rightward nearest-neighbour jumps at rates $\delta, 1, \dots, 1, 0$ (that is,
$(A_+)_{1,2} = \delta$, $(A_+)_{i,i+1} = 1$ for $2 \le i \le S - 1$, row $S$
zero, and diagonal entries minus the outgoing row rate), and let $A_-$ be the
$S \times S$ generator of leftward nearest-neighbour jumps at rates
$0, 1, \dots, 1, \delta\kappa$ ($(A_-)_{i,i-1} = 1$ for $2 \le i \le S - 1$,
$(A_-)_{S,S-1} = \delta\kappa$, row $1$ zero); when $S = 2$ there are no
unit-rate interior rows. Define the detector transition matrices on input
$x \in \X$ by
\begin{equation}\label{eq:lazy}
T_x = I + \eta\big(f(x) A_+ + g(x) A_-\big)
\end{equation}
for small $\eta > 0$, with $R_0 = 1$ and decision $d(S) = 1$, $d(i) = 0$ for
$1 \le i \le S - 1$. Compare \eqref{eq:lazy} with the irreducible path
generators
\begin{equation}\label{eq:L0-L1}
L_0 = d_0(f,g)^{-1} A_+ + A_-, \qquad L_1 = A_+ + d_1(f,g)^{-1} A_-,
\end{equation}
whose unique stationary probability row vectors $\pi_0, \pi_1 \in \R_{>0}^S$ are
reversible ($\pi_{h,i}(L_h)_{i,j} = \pi_{h,j}(L_h)_{j,i}$) and satisfy by
adjacent detailed balance
\begin{equation}\label{eq:pi-ratios}
\frac{\pi_0(1)}{\pi_0(S)} = \kappa\, d_0(f,g)^{S-1}, \qquad
\frac{\pi_1(S)}{\pi_1(1)} = \frac{d_1(f,g)^{S-1}}{\kappa}, \qquad
\sum_{i=2}^{S-1} \pi_h(i) = O(\delta).
\end{equation}

\begin{lemma}[Uniform tail bounds for hidden states]\label{lem:hidden}
Fix $S \ge 2$, $f, g \in \R_{>0}^{\X}$, and $\delta, \kappa > 0$. There exist
constants $\eta_0 > 0$ and $C_1 < \infty$ (depending on $S, f, g, \delta, \kappa$
but independent of $\eta$ and of the source strategy) such that for every
$0 < \eta \le \eta_0$, every upper state interval $E = \{m, m+1, \dots, S\}$
($1 \le m \le S$), and every hidden-state strategy pair
$(A_0, A_1) \in \mathcal{A}_0^{\hd} \times \mathcal{A}_1^{\hd}$,
\begin{equation}\label{eq:hidden-bound}
\begin{aligned}
\limsup_{n \to \infty} \Pr_{0,M,A_0}(R_n \in E) &\le \pi_0(E) + C_1 \sqrt{\eta}, \\
\liminf_{n \to \infty} \Pr_{1,M,A_1}(R_n \in E) &\ge \pi_1(E) - C_1 \sqrt{\eta}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal{F}_n = \sigma(X_1,\dots,X_n)$. Because a hidden-state strategy
$A_h \in \mathcal{A}_h^{\hd}$ depends only on past samples, for every finite
trajectory $(x_1^n, r_0^n)$ one has
\begin{align*}
\Pr_{h,M,A_h}(X_1^n = x_1^n,\ R_0^n = r_0^n)
&= \left(\prod_{t=1}^n A_{h,t}(x_1^{t-1})(x_t)\right) \\
&\quad \times \left(\ind_{\{r_0 = R_0\}} \prod_{t=1}^n (T_{x_t})_{r_{t-1}, r_t}\right).
\end{align*}
Summing over $r_0^n$ shows that the conditional state distribution
$Y_n(j) = \Pr_{h,M,A_h}(R_n = j \mid \mathcal{F}_n)$ obeys the exact
$\mathcal{F}_n$-measurable row recursion $Y_0 = \delta_{R_0}$ and
$Y_n = Y_{n-1} T_{X_n}$ for all $n \ge 1$.

Consider first hypothesis $h = 0$, and write $d_0 = d_0(f,g) > 0$. At step
$n \ge 1$, the chosen law $p_n = A_{0,n}(X_1^{n-1}) \in \PP$ is
$\mathcal{F}_{n-1}$-measurable and satisfies $p_n g / p_n f \ge d_0$, so
\[
\Delta_n := d_0^{-1}(p_n g) - p_n f \ge 0
\]
is $\mathcal{F}_{n-1}$-measurable and bounded uniformly by
$\Delta_{\max} = d_0^{-1} \|g\|_{\infty}$. Define an auxiliary
$\mathcal{F}_n$-measurable comparison row vector $Z_n \in \DeltaS([S])$ on the
same sample space by $Z_0 = \delta_{R_0}$ and $Z_n = Z_{n-1} \widetilde{T}_n$,
where
\[
\widetilde{T}_n = I + \eta\big((f(X_n) + \Delta_n) A_+ + g(X_n) A_-\big)
= T_{X_n} + \eta \Delta_n A_+.
\]
Choose $\eta_0 > 0$ small enough that for all $0 < \eta \le \eta_0$, all
$x \in \X$, and all $\Delta \in [0, \Delta_{\max}]$,
\[
\eta \max\big\{\delta(f(x) + \Delta),\ f(x) + \Delta + g(x),\
\delta\kappa g(x)\big\} \le \frac{1}{2}.
\]
Then $T_{X_n}$ and $\widetilde{T}_n$ are tridiagonal stochastic matrices whose
diagonal entries are all at least $1/2$. For any such tridiagonal matrix $W$ and
upper interval $E = \{m,\dots,S\}$ ($2 \le m \le S$), the column vector
$v = W \ind_E$ satisfies $v_i = 0$ for $i \le m - 2$,
$v_{m-1} = W_{m-1,m} \le 1 - W_{m-1,m-1} \le 1/2 \le W_{m,m} \le v_m$, and
$v_i = 1$ for $i \ge m + 1$, so $0 \le v_1 \le v_2 \le \cdots \le v_S \le 1$.
Summation by parts shows that $W$ preserves stochastic order, while
$Y_{n-1}(\widetilde{T}_n - T_{X_n})\ind_E = \eta \Delta_n Y_{n-1}(m-1)(A_+)_{m-1,m} \ge 0$.
By induction on $n$, $Y_n(E) \le Z_n(E)$ holds pathwise for every upper
interval $E$.

Taking conditional expectations given $\mathcal{F}_{n-1}$ yields
$\E[f(X_n) + \Delta_n \mid \mathcal{F}_{n-1}] = p_n f + \Delta_n = d_0^{-1}(p_n g)$,
and therefore
\[
\E[Z_n - Z_{n-1} \mid \mathcal{F}_{n-1}] = \eta (p_n g)\, Z_{n-1} L_0.
\]
Equip $\R^S$ with the $\pi_0$-weighted inner product
$\langle u, v \rangle_{\pi_0} = \sum_{i=1}^S u_i v_i / \pi_0(i)$. For any row
vector $u \in H_0 = \{w \in \R^S : \sum_{i=1}^S w_i = 0\}$, reversibility of
$(L_0, \pi_0)$ gives the Dirichlet-form identity
\[
-\langle u, u L_0 \rangle_{\pi_0}
= \sum_{i=1}^{S-1} \pi_0(i) (L_0)_{i,i+1}
  \left(\frac{u_{i+1}}{\pi_0(i+1)} - \frac{u_i}{\pi_0(i)}\right)^2
\ge \lambda \|u\|_{\pi_0}^2
\]
for a spectral-gap constant $\lambda > 0$ depending only on $(S, L_0)$, since
the sum vanishes on the compact unit sphere of $H_0$ only when $u / \pi_0$ is
constant, which forces $u = 0$. Writing $u_{n-1} = Z_{n-1} - \pi_0 \in H_0$,
noting $\pi_0 L_0 = 0$, $p_n g \ge g_{\min} := \min_{x \in \X} g(x) > 0$, and
$\|Z_n - Z_{n-1}\|_{\pi_0} \le K_0 \eta$ for a constant $K_0 < \infty$
independent of $\eta$ and $A_0$, expanding $\|Z_n - \pi_0\|_{\pi_0}^2$ gives
\[
\E\big[\|Z_n - \pi_0\|_{\pi_0}^2 \bigm| \mathcal{F}_{n-1}\big]
\le (1 - 2 \eta \lambda g_{\min}) \|u_{n-1}\|_{\pi_0}^2 + K_0^2 \eta^2.
\]
Decreasing $\eta_0$ if necessary so that $2 \eta_0 \lambda g_{\min} < 1$,
iterating in unconditional expectation from
$a_0 = \|\delta_{R_0} - \pi_0\|_{\pi_0}^2$ yields
\[
\E\big[\|Z_n - \pi_0\|_{\pi_0}^2\big]
\le (1 - 2 \eta \lambda g_{\min})^n a_0 + \frac{K_0^2 \eta}{2 \lambda g_{\min}}
\qquad (n \ge 0).
\]
By Cauchy--Schwarz,
$|Z_n(E) - \pi_0(E)| \le \sqrt{\pi_0(E)}\, \|Z_n - \pi_0\|_{\pi_0}
\le \|Z_n - \pi_0\|_{\pi_0}$, so
$\limsup_{n \to \infty} \Pr_{0,M,A_0}(R_n \in E)
\le \limsup_{n \to \infty} \E[Z_n(E)]
\le \pi_0(E) + K_0 (2\lambda g_{\min})^{-1/2} \sqrt{\eta}$.

Under hypothesis $h = 1$, replace $g(X_n)$ instead by
$g(X_n) + \widetilde{\Delta}_n$ with
$\widetilde{\Delta}_n = d_1(f,g)^{-1}(q_n f) - q_n g \ge 0$, where
$q_n = A_{1,n}(X_1^{n-1}) \in \QQ$.
Increasing the leftward rate shifts rows downward in stochastic order, giving
$Z_n(E) \le Y_n(E)$ pathwise and conditional drift $\eta (q_n f) Z_{n-1} L_1$
toward $\pi_1$, and the identical $\pi_1$-weighted square estimate gives the
second inequality in \eqref{eq:hidden-bound}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:risk}]
Taking $E = \{S\}$ in Lemma~\ref{lem:hidden} and noting that the uniform bound
in the proof holds with a uniform exponential transient $(1 - c\eta)^n a_0$
for the mean square, \eqref{eq:pi-ratios} gives for the hidden-state
experiment
\[
e_0^{\hd}(M) \le \frac{1}{1 + t} + O(\delta) + C_1 \sqrt{\eta}, \qquad
e_1^{\hd}(M) \le \frac{t}{D' + t} + O(\delta) + C_1 \sqrt{\eta},
\]
with $D' = (d_0(f,g) d_1(f,g))^{S-1}$ and $\kappa = t / d_0(f,g)^{S-1}$. In
both experiments (using \eqref{eq:param} for $\ov$), Lemma~\ref{lem:dual}
furnishes positive weights making $D'$ arbitrarily close to $D = D_{\star}(S)$.
With those weights fixed, fix $t > 0$ (hence $\kappa$), choose $\delta > 0$
small, and in $\hd$ then choose $\eta > 0$ small (sending $\eta \downarrow 0$
before $\delta \downarrow 0$). When $D < \infty$, the resulting error pairs
approach $(1/(1+t), t/(D+t)) \in \Ec_D^{\circ}$. Indeed, any limit
point lies coordinatewise below or at that pair, so the converse forces
equality in both coordinates. Because every point
$(\alpha,\beta) \in [0,1]^2$ with $(1-\alpha)(1-\beta) < D\alpha\beta$ either
lies on the top/right edges (attained by constant $d$) or lies in $(0,1)^2$
strictly northeast of some curve point $(1/(1+t), t/(D+t))$, upward closure of
$\U_S^{\star}$ shows that every strict-inequality pair belongs to $\U_S^{\star}$
and closes to $\overline{\U_S^{\star}}$ in \eqref{eq:answer}. When $D = \infty$,
taking $t = \sqrt{D'}$ along $D' \to \infty$ sends both coordinates to $0$, so
$(0,1]^2 \subseteq \U_S^{\star}$ and $\overline{\U_S^{\star}} = [0,1]^2$. Taking
the infimum of $\max\{\alpha,\beta\}$ over $\U_S^{\star}$ yields
$R_{\star}^*(S) = (1+\sqrt{D})^{-1}$, and Proposition~\ref{prop:three-law}
supplies the three-law reduction.
\end{proof}

\section{Boundary attainment for finite comparison constants and explicit two-state separation}\label{sec:attainment}

\subsection{Nonattainment for three or more states}\label{subsec:nonattainment}

When $D = D_{\star}(S) = 1$ ($S \ge 2$), choosing state $1$ ($d(1) = 0$) with
probability $1 - \alpha$ and state $2$ ($d(2) = 1$) with probability $\alpha$
independently at every step achieves $(e_0^{\star}(M), e_1^{\star}(M)) = (\alpha, 1-\alpha)$,
attaining all of $\Ec_1^{\circ}$.

Suppose now that $S \ge 3$ and $1 < D = D_{\star}(S) < \infty$, and assume for
contradiction that some $S$-state detector $M$ satisfies
$e_0^{\star}(M) \le \alpha$ and $e_1^{\star}(M) \le \beta$ for an interior curve
point $(\alpha,\beta) \in \Ec_D^{\circ} \cap (0,1)^2$. Consider first
$\star = \ov$, so $D = C\gamma^{S-2}$. Because $D > 1$, \eqref{eq:unit-equiv}
forces $b_0 > 1$, $c_0 > 1$, $C = b_0 c_0 > 1$, and $\gamma \ge C > 1$; in
particular $\gamma^{S-2} < C\gamma^{S-2} = D$. Take $\tau_k \downarrow 0$ and
full-support vectors $h_{\tau_k} \to \delta_{R_0}$ in Lemmas~\ref{lem:fixed}
and~\ref{lem:reset}, passing to a subsequence along which the reset stationary
laws $\mu^{(k)}, \nu^{(k)}$ converge to $\mu, \nu \in \DeltaS([S])$. By
Lemma~\ref{lem:reset}, $\mu(E_1) \le e_0^{\ov}(M) \le \alpha$ and
$\nu(E_0) \le e_1^{\ov}(M) \le \beta$, while \eqref{eq:odds} gives
\begin{align*}
D \alpha\beta = (1-\alpha)(1-\beta)
&\le \big(1 - \mu(E_1)\big)\big(1 - \nu(E_0)\big) \\
&\le \left(\liminf_{k \to \infty} \frac{\max_i r_i^{(k)}}{\min_i r_i^{(k)}}\right)
    \mu(E_1)\nu(E_0)
\le D \alpha\beta.
\end{align*}
Strict monotonicity of $(1-x)(1-y) - Dxy$ on $(0,1)^2$ forces
$\mu(E_1) = \alpha \in (0,1)$, $\nu(E_0) = \beta \in (0,1)$, and
$\lim_{k \to \infty} (\max_i r_i^{(k)} / \min_i r_i^{(k)}) = D$.

Because any tie in $r^{(k)}$ bounds its spread by $\gamma^{S-2} < D$, for all
large $k$ the ratios $r_1^{(k)},\dots,r_S^{(k)}$ are strictly distinct. Passing
to a further subsequence and relabelling $[S]$ so that
$r_1^{(k)} < r_2^{(k)} < \cdots < r_S^{(k)}$ for all $k$, Lemma~\ref{lem:fixed}
forces $\alpha_1^L = 1$, $\alpha_S^H = 1$, and $\alpha_i^M = 1$ for every
$2 \le i \le S - 1$; hence the unreset transition matrices $P$ and $Q$ are fixed
pure matrices independent of $k$. Because $\sum_{i=1}^S \mu_i^{(k)} r_i^{(k)} = 1$
and $r_S^{(k)} / r_1^{(k)} \le D$, every coordinate $r_i^{(k)}$ lies in the
compact interval $[1/D, D]$. Extracting a subsequence with $r_i^{(k)} \to r_i \in [1/D,D]$,
we have $\nu_i = r_i \mu_i$ and the $S - 1$ cut factors in \eqref{eq:cuts} must
each saturate their upper bounds ($b_0 c > 1$, $\gamma > 1$, and $b c_0 > 1$)
since their product tends to $D$; thus $r_1 < r_2 < \cdots < r_S$ and
$r_S / r_1 = D$. Equality in \eqref{eq:odds} between the conditional means of
$r$ on $E_1$ and $E_0$ and the extreme ratio $r_S / r_1$ then forces $\mu$ (and
hence $\nu = r \odot \mu$) to vanish outside $\{1,S\}$, with
$\mu_1 = 1 - \alpha > 0$, $\mu_S = \alpha > 0$, $\nu_1 = \beta > 0$, and
$\nu_S = 1 - \beta > 0$. Passing $\mu^{(k)} P'^{(k)} = \mu^{(k)}$ and
$\nu^{(k)} Q'^{(k)} = \nu^{(k)}$ to the limit $\tau_k \downarrow 0$ gives
$\mu P = \mu$ and $\nu Q = \nu$, so neither $1$ nor $S$ can transition to any
interior state $j \in \{2,\dots,S-1\}$ in $P$ or $Q$.

Two cases remain for $P_{1S}$:
\begin{itemize}
\item If $P_{1S} > 0$, balance $\mu_1 P_{1S} = \mu_S P_{S1}$ gives $P_{S1} > 0$;
row $S$ uses $H$ ($p_H \le c_0 q_H$), so $Q_{S1} \ge P_{S1}/c_0 > 0$, and
$\nu_1 Q_{1S} = \nu_S Q_{S1}$ gives $Q_{1S} > 0$. Dividing the two balance
equations yields
\[
D = \frac{r_S}{r_1} = \frac{Q_{1S}}{P_{1S}} \cdot \frac{P_{S1}}{Q_{S1}}
\le b_0 c_0 = C < C\gamma^{S-2} = D,
\]
a contradiction.
\item If $P_{1S} = 0$, then $P_{1j} = 0$ for all $j \ne 1$, and because row $1$
uses $L$ ($q_L \le b_0 p_L$), $Q_{1j} = 0$ for all $j \ne 1$ as well; state $1$
is absorbing in both $P$ and $Q$. Consequently, for every $k$ and every
$j \in \{2,\dots,S\}$, $Q'^{(k)}_{1j} = \tau_k h_{\tau_k,j} = P'^{(k)}_{1j}$.
The first cut $I = \{1\}$, $J = \{2,\dots,S\}$ therefore obeys
\eqref{eq:row-cut-bounds} with $B = 1$ in place of $b_0$, forcing
$r_2^{(k)} / r_1^{(k)} \le c$ and in the limit $r_2 / r_1 \le c < b_0 c$,
contradicting saturation of the first cut.
\end{itemize}
This proves Theorem~\ref{thm:finite}(2) for $\star = \ov$. For $\star = \hd$
with $S \ge 3$ and $1 < \gamma^{S-1} < \infty$, restrict $(\PP,\QQ)$ to the
singleton classes $(\{p_*\}, \{q_*\})$ realizing $\gamma$: their observed curve
has $D_{\ov}(S) = \gamma \cdot \gamma^{S-2} = \gamma^{S-1} = D_{\hd}(S)$ and uses
only i.i.d.\ strategies admissible in $\hd$, reducing nonattainment to the case
just proved.

\subsection{Two-state attainment criteria and curved counterexample}\label{subsec:two-state-attainment}

\begin{proof}[Proof of Theorem~\ref{thm:finite}(3)]
Let $S = 2$ and $1 < D = D_{\star}(2) < \infty$. If $M$ attains an interior
point $(\alpha,\beta) \in \Ec_D^{\circ} \cap (0,1)^2$, then
$e_0^{\star}(M) = \alpha \in (0,1)$ and $e_1^{\star}(M) = \beta \in (0,1)$, so
$d$ takes both values; relabel the states as $\{0,1\}$ with $d(0) = 0$ and
$d(1) = 1$, and set $F(x) = K(1 \mid 0, x)$ and $G(x) = K(0 \mid 1, x)$.

In the observed-state experiment ($D = C = b_0 c_0 \in (1,\infty)$), suppose
first $R_0 = 0$. If $\min_{q \in \QQ} qF = 0$, choosing $q_0 \in \QQ$ with
$q_0 F = 0$ traps the chain at $0$ forever and forces $e_1^{\ov}(M) = 1$; thus
$\min_{q \in \QQ} qF > 0$, and $q_L \le b_0 p_L$ gives $\max_{p \in \PP} pF > 0$.
If $\min_{p \in \PP} pG = 0$, the stationary observed-state strategy using
$p_0 \in \operatorname{argmax}_{p \in \PP} pF$ at state $0$ and
$p_1 \in \operatorname{argmin}_{p \in \PP} pG$ at state $1$ absorbs at state $1$
and forces $e_0^{\ov}(M) = 1$; thus $\min_{p \in \PP} pG > 0$, and
$p_H \le c_0 q_H$ gives $\max_{q \in \QQ} qG > 0$. The case $R_0 = 1$ follows by
interchanging hypotheses. Lemma~\ref{lem:occupation} and the worst-row
stationary policies now give exact errors
\begin{equation}\label{eq:two-state-exact-odds}
\frac{1 - e_0^{\ov}(M)}{e_0^{\ov}(M)}
= \frac{\min_{p \in \PP} pG}{\max_{p \in \PP} pF},
\qquad
\frac{1 - e_1^{\ov}(M)}{e_1^{\ov}(M)}
= \frac{\min_{q \in \QQ} qF}{\max_{q \in \QQ} qG}.
\end{equation}
Multiplying yields $C = B(F) A(G) \le b_0 c_0 = C$, forcing $B(F) = b_0$ and
$A(G) = c_0$. Conversely, if $F_0, G_0 \in \R_{\ge 0}^{\X}$ witness
\eqref{eq:tests}, then for any $t > 0$ scaling $F_1 = F_0 / \max_p p F_0$,
$G_1 = t G_0 / \min_p p G_0$, and dividing both by
$\max\{1, \|F_1\|_{\infty}, \|G_1\|_{\infty}\}$ produces transition probabilities
$F, G \in [0,1]^{\X}$ attaining $(1/(1+t), t/(C+t))$ via
\eqref{eq:two-state-exact-odds}, without requiring $\gamma < \infty$.

In the hidden-state experiment ($D = \gamma \in (1,\infty)$), let
$(p,q) \in \PP \times \QQ$ satisfy $q \le b p$ and $p \le c q$ with $b, c > 1$
and $bc = \gamma$, so $S_0 := \su(p) = \su(q)$. Against the i.i.d.\ pair
$(p,q)$, $M$ must already attain $(\alpha,\beta) \in \Ec_{\gamma}^{\circ}$. Applying
the singleton observed case to $(\{p\},\{q\})$ gives $\alpha_0 := pF > 0$,
$\beta_0 := pG > 0$, $qF > 0$, $qG > 0$, and
\[
\frac{qF}{pF} = \max_{x \in S_0} \frac{q(x)}{p(x)} = b > 1, \qquad
\frac{pG}{qG} = \max_{x \in S_0} \frac{p(x)}{q(x)} = c > 1.
\]
Hence on $S_0$, $F$ is supported on $\{x \in S_0 : q(x)/p(x) = b\}$ and $G$ is
supported on the disjoint set $\{x \in S_0 : q(x)/p(x) = 1/c\}$; in particular,
there exist letters $x_+, x_- \in S_0$ with $F(x_+) > 0$, $G(x_+) = 0$ and
$G(x_-) > 0$, $F(x_-) = 0$.

Let $y_n = \Pr(R_n = 1 \mid \mathcal{F}_n) \in [0,1]$, which updates on sample
$x$ by $y \mapsto y + (1-y)F(x) - y G(x)$. Under i.i.d.\ $p$, the error is
$\alpha = \alpha_0 / (\alpha_0 + \beta_0)$. Suppose for contradiction that some
$p' \in \PP$ satisfies either $p' F > \alpha_0$ or $p' G < \beta_0$. Then the
affine extra-drift function
\[
H(y) = (1 - y)(p' F - \alpha_0) - y(p' G - \beta_0)
\]
satisfies either $H(0) = p' F - \alpha_0 > 0$ or $H(1) = \beta_0 - p' G > 0$.
Because $m$ consecutive draws of $x_-$ map any $y \in [0,1]$ to
$(1 - G(x_-))^m y \le (1 - G(x_-))^m$ while $m$ consecutive draws of $x_+$ map
any $y \in [0,1]$ to $1 - (1 - F(x_+))^m (1 - y) \ge 1 - (1 - F(x_+))^m$, we may
fix $m \ge 1$, $\epsilon > 0$, and $x_* \in \{x_-, x_+\}$ ($p(x_*) > 0$) such
that $m$ consecutive draws of $x_*$ drive every starting $y \in [0,1]$ into
$\{y : H(y) \ge \epsilon\}$. Partition steps into blocks of length $m + 1$: on
the first $m$ draws of each block play $p$, and on the $(m+1)$-st draw play $p'$
if $H(y_{n-1}) > 0$ and $p$ otherwise (a valid strategy in $\mathcal{A}_0^{\hd}$).
Then $\E[y_n - y_{n-1}] = \alpha_0 - (\alpha_0 + \beta_0)\E[y_{n-1}] + \E[B_n]$
with $B_n \ge 0$ everywhere and $\E[B_{r(m+1)}] \ge \epsilon\, p(x_*)^m > 0$ for
every block $r \ge 1$. Averaging over $K$ full blocks and letting $K \to \infty$
forces
\[
e_0^{\hd}(M) \ge \frac{\alpha_0}{\alpha_0 + \beta_0}
+ \frac{\epsilon\, p(x_*)^m}{(m+1)(\alpha_0 + \beta_0)} > \alpha,
\]
a contradiction. Thus $p$ simultaneously maximizes $p' \mapsto p' F$ and
minimizes $p' \mapsto p' G$ on $\PP$; symmetrically, $q$ simultaneously
minimizes $q' \mapsto q' F$ and maximizes $q' \mapsto q' G$ on $\QQ$. Hence
$\gamma = (qF/pF)(pG/qG) = B(F)A(G) \le C \le \gamma$, forcing $C = \gamma$ and
\eqref{eq:tests}. Conversely, when $C = \gamma$ and \eqref{eq:tests} holds, the
observed two-state detector already guarantees $(\alpha,\beta)$ against
$\mathcal{A}_h^{\ov} \supseteq \mathcal{A}_h^{\hd}$.
\end{proof}

\begin{proposition}[Polytope attainment of one-sided tests]\label{prop:polytope-tests}
If $\PP = \co(V_{\PP})$ and $\QQ = \co(V_{\QQ})$ are polytopes ($|V_{\PP}|,
|V_{\QQ}| < \infty$) and $C < \infty$, then the two one-sided tests in
\eqref{eq:tests} exist.
\end{proposition}

\begin{proof}
Consider the finite linear program maximizing $t \in \R$ over
$(F, t) \in \R_{\ge 0}^{\X} \times \R$ subject to $p F \le 1$ for all
$p \in V_{\PP}$ and $q F \ge t$ for all $q \in V_{\QQ}$. By
Lemma~\ref{lem:dual} and $q_L \le b_0 p_L$, its supremum over feasible pairs
with $\max_{p \in \PP} pF > 0$ is $b_0 \in [1,\infty)$ (if $pF = 0$ on $V_{\PP}$,
then $q_L F \le b_0 p_L F = 0$, giving $t \le 0 < b_0$). Because the image of a
polyhedron under linear projection onto the $t$-coordinate is closed
(Fourier--Motzkin elimination), the maximum $t = b_0 \ge 1$ is attained by some
$F \ge 0$ with $0 < \max_p pF \le 1$. Interchanging $\PP$ and $\QQ$ yields $G$.
\end{proof}

\begin{example}[Curved compact convex failure of two-state attainment]\label{ex:curved-two-state}
On $\X = \{a,b,c\}$, take $\PP = \{p\}$ with $p = (1/2, 1/2, 0)$ and
\[
\QQ = \co\big\{q_s = (1/4 + s - s^2,\, 3/4 - s,\, s^2) : 0 \le s \le 1/8\big\}.
\]
Because $p(c) = 0$ while $s^2 > 0$ for all $s \in (0, 1/8]$, the only member of
$\QQ$ with $q(c) = 0$ is $q_0 = (1/4, 3/4, 0)$. Thus $q \le b' p$ holds only at
$q = q_0$, giving $b_0 = (3/4)/(1/2) = 3/2$ and $\gamma = (3/2) \cdot 2 = 3$
(at $q_0$), while $p \le c' q$ is minimized at $s = 1/8$
($q_{1/8} = (23/64, 40/64, 1/64)$) with $c_0 = (1/2)/(23/64) = 32/23$ and
$C = 48/23 < 3 = \gamma$. For any $F \in \R_{\ge 0}^3$ with $pF > 0$,
$q_0 F / pF = (F_1 + 3F_2)/(2F_1 + 2F_2) \le 3/2$ with equality only when
$F_1 = 0$ and $F_2 > 0$; yet for small $s > 0$,
$q_s F = q_0 F - s F_2 + s^2 F_3 < q_0 F$, so $B(F) < b_0$ and
$\Ec_{48/23}^{\circ} \cap \U_2^{\ov} = \varnothing$ (whereas the two-witness
polytope reduction $\co\{q_0,q_{1/8}\}$ has $B((0,1,9)) = 3/2 = b_0$).

Even when $C = \gamma < \infty$, two-state attainment can fail in both models:
on $\X = \{a,b,c,d\}$, take $\PP = \{p\}$ with $p = (1/2, 1/4, 1/4, 0)$ and
\[
\QQ = \co\big\{q_s = (1/4,\, 1/4 + s - s^2,\, 1/2 - s,\, s^2) :
0 \le s \le 1/8\big\}.
\]
Again only $q_0 = (1/4, 1/4, 1/2, 0)$ has $q(d) = 0$, giving $b_0 = 2$ and
$\gamma = 4$, while $q(a) = 1/4$ is constant across $\QQ$, giving
$c_0 = (1/2)/(1/4) = 2$ (also attained at $q_0$) and $C = \gamma = 4$. For $F\ge0$ with $pF>0$, equality
$q_0 F = 2(pF)$ forces $F_1 = F_2 = 0$ and $F_3 > 0$, whereupon
$q_s F = q_0 F - s F_3 + s^2 F_4 < q_0 F$ for small $s > 0$; by
Theorem~\ref{thm:finite}(3), $\Ec_4^{\circ} \cap \U_2^{\ov} =
\Ec_4^{\circ} \cap \U_2^{\hd} = \varnothing$.
\end{example}

\subsection{Explicit two-state separation and quadratic certificate}\label{subsec:explicit-two-state}

We now examine the three-letter family of Managoli and
Prabhakaran~\cite[Section~VI-A and Appendix~B, Lemmas~3--4, pp.~13, 18--20]{ManagoliPrabhakaran2026},
establishing both why greedy pure sorting fails in Lemma~\ref{lem:fixed} and
how an explicit rational two-state detector separates hidden states from
decision feedback via an elementary sum-of-squares potential.

\begin{example}[Strict $C < \gamma$ gap and failure of pure sort-and-reassign]\label{ex:mp}
On $\X = \{a,b,c\}$, let
\begin{equation}\label{eq:mp-family}
\PP = \left\{p_z = \left(\frac{z}{2},\, \frac{1-z}{4},\, \frac{3-z}{4}\right) :
0 \le z \le 1\right\}, \qquad
\QQ = \left\{q = \left(\frac{1}{3},\, \frac{1}{3},\, \frac{1}{3}\right)\right\}.
\end{equation}
Here $\max_{z \in [0,1]} \min_x p_z(x) = 1/6$ at $z = 1/3$
($p_{1/3} = (1/6, 1/6, 2/3)$), giving $b_0 = (1/3)/(1/6) = 2$ with $L = (p_{1/3}, q)$;
$\min_{z \in [0,1]} \max_x p_z(x) = 1/2$ at $z = 1$ ($p_1 = (1/2, 0, 1/2)$),
giving $c_0 = (1/2)/(1/3) = 3/2$ with $H = (p_1, q)$; and
$\max_x p_z(x) / \min_x p_z(x)$ decreases on $[0, 1/3]$ and increases on
$[1/3, 1]$ with minimum $\gamma = 4$ at $z = 1/3$. Thus $C = 3 < 4 = \gamma$,
and by Theorems~\ref{thm:risk} and~\ref{thm:finite} the minimax risks for
$S \ge 2$ are
\[
R_{\ov}^*(S) = \frac{1}{1 + 2^{S-2}\sqrt{3}}
\qquad \text{and} \qquad
R_{\hd}^*(S) = \frac{1}{1 + 2^{S-1}},
\]
among which only $R_{\ov}^*(2) = (1+\sqrt{3})^{-1}$ is attained (witnessed by
the polytope tests $F_0 = (1,2,0)$ and $G_0 = (0,0,1)$).

Even at $S = 2$ on \eqref{eq:mp-family}, one cannot replace the continuous
simplex-projection fixed point of Lemma~\ref{lem:fixed} by sorting stationary
likelihood ratios and assigning pure $L$ and $H$: take the two-state machine
where state $1$ always jumps to state $2$, while state $2$ stays at $2$ on
letter $a$ and moves to $1$ on $\{b,c\}$. If state $2$ sees letter $a$ with
probability $w$, its unreset stationary mass is $1/(2-w)$ (compared with $3/5$
under $q$ where $w = 1/3$). Assigning $H$ ($w = 1/2 > 1/3$) at state $2$ gives
stationary mass $2/3 > 3/5$, making $r_2 = 9/10 < 6/5 = r_1$ the \emph{smaller}
ratio; assigning $L$ ($w = 1/6 < 1/3$) at state $2$ gives stationary mass
$6/11 < 3/5$, making $r_2 = 11/10 > 22/25 = r_1$ the \emph{larger}
ratio. The state-$2$ row must mix $L,H$ equally to obtain a tie.
Indeed with a common reset its state-$2$ mass is
$(1-\tau+\tau h_2)/(1+(1-\tau)(1-w))$, strictly increasing in $w$
for $0\le\tau<1$. The choice at state $1$ has no effect.
\end{example}

\begin{proposition}[Explicit two-state rational detector and sum-of-squares certificate]\label{prop:two-state-explicit}
Consider the three-letter model \eqref{eq:mp-family} with two states $\{0,1\}$
labelled $d(0) = 0$, $d(1) = 1$, and transition probabilities
$F(x) = K(1 \mid 0, x)$, $G(x) = K(0 \mid 1, x)$, with either prescribed initial state.
\begin{enumerate}
\item The detector with $F = (\frac{1}{2}, 1, 0)$ and
$G = (0, 0, \frac{\sqrt{3}}{2})$ attains
$\max\{e_0^{\ov}(M), e_1^{\ov}(M)\} = (1 + \sqrt{3})^{-1}$, which is optimal
both under observed states and under decision-only feedback ($\dc$).
\item For every integer $k \ge 1$, set $\eta = \frac{1}{64 k^2}$ and define the
rational detector $M_k$ by
\begin{equation}\label{eq:rational-two-state}
F_k = \eta(1, 3, 0), \qquad G_k = \eta(0, 0, 2).
\end{equation}
Then $e_1^{\hd}(M_k) = \frac{1}{3}$ and
$e_0^{\hd}(M_k) \le \frac{1}{3} + \frac{1}{40 k}$ against every adaptive
sample-only strategy in $\mathcal{A}_0^{\hd}$. In particular, already at $k = 1$
($\eta = 1/64$), $M_1$ has rational transition probabilities and satisfies
\[
\max\big\{e_0^{\hd}(M_1),\, e_1^{\hd}(M_1)\big\}
\le \frac{43}{120} < \frac{1}{1 + \sqrt{3}} = R_{\ov}^*(2) = R_{\dc}^*(2),
\]
whereas revealing previous decisions on $M_k$ allows the source to force error
$\frac{3}{7} > \frac{1}{1 + \sqrt{3}}$ under hypothesis $h = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), $p_z F = \frac{z}{4} + \frac{1-z}{4} = \frac{1}{4}$ and
$p_z G = \frac{3-z}{8}\sqrt{3} \ge \frac{\sqrt{3}}{4}$ for all $z \in [0,1]$,
while $q F = \frac{1}{2}$ and $q G = \frac{\sqrt{3}}{6}$, so
\eqref{eq:two-state-exact-odds} gives
$e_0^{\ov}(M) = e_1^{\ov}(M) = (1+\sqrt{3})^{-1}$, and Remark~\ref{rem:feedback}
identifies $\dc$ with $\ov$ at $S = 2$.

For (2), under $h = 1$ ($\QQ = \{q\}$), the forward and backward jump rates of
$M_k$ are $q F_k = \frac{4}{3}\eta$ and $q G_k = \frac{2}{3}\eta$.
The error is the mass at state zero, hence
$e_1^{\hd}(M_k)=qG_k/(qF_k+qG_k)=(2/3)/(4/3+2/3)=1/3$.
Under $h = 0$ with
decision feedback, playing $p_0 = (0, 1/4, 3/4)$ in state $0$ and
$p_1 = (1/2, 0, 1/2)$ in state $1$ gives rates $p_0 F_k = \frac{3}{4}\eta$ and
$p_1 G_k = \eta$, forcing long-run error $\frac{3/4}{3/4 + 1} = \frac{3}{7}$.

Now assume no detector feedback ($\mathcal{A}_0^{\hd}$), and let
$y_n = \Pr(R_n = 1 \mid \mathcal{F}_n) \in [0,1]$. On step $n + 1$, if the
source selects $p_z \in \PP$ ($z \in [0,1]$) and $y = y_n$, then
$y' := y_{n+1} = y + \eta J(X_{n+1}, y)$, where
$J(\cdot, y) = (1 - y,\, 3(1 - y),\, -2y)$ on $(a,b,c)$. Writing
$u = y - \frac{1}{3}$ and $\lambda(z) = \frac{3(3-z)}{4} \in [\frac{3}{2}, \frac{9}{4}]$,
direct expectation under $p_z$ yields $\E_{p_z}[J] = -\lambda(z) u$ and
\begin{align*}
3 - \E_{p_z}[J^2]
&= 3 - \frac{9 - 7z}{4}(1-y)^2 - (3-z)y^2 \\
&= \frac{3 + 7z}{4}(1-y)^2 + z y^2 + 6 y(1-y) \ge 0.
\end{align*}
Define the bounded quadratic potential
$V_k(y) = \frac{8 u + 4 k u^2}{15 \eta}$ on $[0,1]$. Expanding
$V_k(y + \eta J) - V_k(y) = \frac{8 + 8 k u}{15} J + \frac{4 k \eta}{15} J^2$
with $\eta = \frac{1}{64 k^2}$ produces the exact polynomial slack identity
\begin{equation}\label{eq:sos-slack}
\begin{aligned}
\left(\frac{1}{3} + \frac{1}{40 k}\right)
  &- \Big(y + \E_{p_z}\big[V_k(y') - V_k(y)\big]\Big) \\
  &= \frac{4k}{5}\left[(1-z)\left(u + \frac{1}{8k}\right)^2
     + z\left(u - \frac{1}{8k}\right)^2\right] \\
  &\quad + \frac{2k(1-z)}{5} u^2
     + \frac{4 k \eta}{15}\big(3 - \E_{p_z}[J^2]\big) \ge 0
\end{aligned}
\end{equation}
for every $z \in [0,1]$ and $y \in [0,1]$. Taking unconditional expectations in
\eqref{eq:sos-slack} at step $n + 1$ and telescoping from $n = 0$ to $N - 1$
gives
\[
\frac{1}{N} \sum_{n=0}^{N-1} \E[y_n]
\le \frac{1}{3} + \frac{1}{40 k} + \frac{V_k(y_0) - \E[V_k(y_N)]}{N}.
\]
Because $V_k$ is bounded on $[0,1]$ for fixed $k$ and shifting $\sum_{n=0}^{N-1} \E[y_n]$
to $\sum_{n=1}^N \E[y_n]$ changes the average by at most $1/N$, taking
$\limsup_{N \to \infty}$ and then $\sup_{A_0 \in \mathcal{A}_0^{\hd}}$ gives
$e_0^{\hd}(M_k) \le \frac{1}{3} + \frac{1}{40 k}$. At $k = 1$ the upper bound equals
$\frac{43}{120}$, and $3 \cdot 43^2 = 5547 < 5929 = 77^2$ implies
$\frac{43}{120} < \frac{1}{1+\sqrt{3}}$. Taking the faster valid
step size $\tilde{\eta} = \frac{1}{8 k^2}$ violates the one-step inequality
(also replacing $\eta$ in $V_k$) $y + \E_{p_z}[V_k(y') - V_k(y)] \le \frac{1}{3} + \frac{1}{40 k}$ at
$k = 1, z = 0, y = \frac{1}{3}$ by $\frac{7}{360}$. This tests only the one-step bound.
\end{proof}

\section{Exact zero-error budgets and the infinite-comparison boundary}\label{sec:zero}

\subsection{Reachability, closed classes, and simultaneous zeros}\label{subsec:simultaneous-zero}

Retain the restricted law sets $\PP[B], \QQ[B]$ and support unions
$U, V, T, U_1, V_1$ from \eqref{eq:restricted-supports}--\eqref{eq:UVT}. Because
$\X$ is finite and $\PP[B], \QQ[B]$ are convex, every nonempty support union
$U(B)$ (respectively, $V(B)$) is realized as the exact support of a single
\emph{full-$U(B)$ law} $\bar{p}_{U(B)} \in \PP[B]$ (respectively,
$\bar{q}_{V(B)} \in \QQ[B]$) obtained by averaging one witness per letter.

For a fixed detector $M = ([S], R_0, K, d)$, let $R_U \subseteq [S]$ denote the
set of states reachable from $R_0$ in $m \ge 0$ steps via positive-probability
transitions on letters of $U$; in particular $R_0 \in R_U$ ($m = 0$), $R_U$ is
closed under all positive-probability transitions on letters in $U$, and
$R_U = \{s \in [S] : \exists m \ge 0,\ \Pr_{R_0, \bar{p}_U}(R_m = s) > 0\}$.
Define $R_V \subseteq [S]$ analogously using $V$.

\begin{lemma}[Recurrent labels under zero error]\label{lem:closed-class}
If $e_0^{\hd}(M) = 0$ (hence also if $e_0^{\ov}(M) = 0$), then for every
$p \in \PP$ and every state $s \in R_U$, every closed communicating class
$\mathcal{C} \subseteq [S]$ of the Markov matrix $K_p$ reachable in $m' \ge 0$
steps from $s$ satisfies $d(j) = 0$ for all $j \in \mathcal{C}$. Symmetrically,
if $e_1^{\hd}(M) = 0$, every closed communicating class of $K_q$ ($q \in \QQ$)
reachable from $R_V$ satisfies $d \equiv 1$.
\end{lemma}

\begin{proof}
Pick $m_s \ge 0$ with $\Pr_{R_0, \bar{p}_U}(R_{m_s} = s) > 0$, and consider the
deterministic open-loop strategy $A_0 \in \mathcal{A}_0^{\hd}$ that uses
$\bar{p}_U$ for the first $m_s$ steps and $p$ at every step $n > m_s$. Under
$A_0$, the chain enters $\mathcal{C}$ at step $m_s + m'$ with some probability
$\eta > 0$ and never leaves $\mathcal{C}$ thereafter. Because $\mathcal{C}$ is
finite and irreducible under $K_p$, its unique stationary distribution
$\pi_{\mathcal{C}}$ assigns strictly positive mass $\pi_{\mathcal{C}}(j) > 0$ to
every $j \in \mathcal{C}$, so
$\liminf_{N \to \infty} N^{-1} \sum_{n=1}^N \Pr_{0,M,A_0}(R_n = j) \ge \eta \pi_{\mathcal{C}}(j) > 0$.
Having $d(j) = 1$ for any $j \in \mathcal{C}$ would force
$e_0^{\hd}(M) \ge \eta \pi_{\mathcal{C}}(j) > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zero}]
(1) If $\PP[T] = \varnothing$, then $\eta_0 := \min_{p \in \PP} p(U \setminus V) > 0$
by compactness of $\PP$. The deterministic $2$-state detector starting at state
$1_{\mathrm{init}}$ ($d = 1$) and absorbing permanently at $0_{\mathrm{abs}}$
($d = 0$) upon seeing any letter in $U \setminus V$ satisfies
$\Pr_{0,M,A_0}(R_n = 1_{\mathrm{init}}) \le (1 - \eta_0)^n$ for every
$A_0 \in \mathcal{A}_0^{\ov}$ (so $e_0^{\ov}(M) = 0$) and never leaves
$1_{\mathrm{init}}$ under $h = 1$ since $q(U \setminus V) = 0$ for all
$q \in \QQ$ (so $e_1^{\ov}(M) = 0$). Interchanging hypotheses handles
$\QQ[T] = \varnothing$, while \eqref{eq:one-state} rules out $S = 1$.

(2) Assume $\PP[T] \ne \varnothing$ and $\QQ[T] \ne \varnothing$ (so $U_1, V_1 \ne \varnothing$).
Suppose $\QQ[U_1] \ne \varnothing$ and $e_0^{\hd}(M) = 0$. Let
$\mathcal{C} \subseteq R_U$ be a closed communicating class of $K_{\bar{p}_{U_1}}$
reachable from $R_0$; by Lemma~\ref{lem:closed-class}, $d \equiv 0$ on
$\mathcal{C}$, and $\mathcal{C}$ is closed under all letters of $U_1$. Because
$U_1 \subseteq T \subseteq V = \su(\bar{q}_V)$, $\mathcal{C}$ is reached from
$R_0$ at some fixed step $m_1 \ge 0$ with positive probability $\eta_1 > 0$
under i.i.d.\ $\bar{q}_V$. Under $h = 1$, playing the open-loop strategy in
$\mathcal{A}_1^{\hd}$ that uses $\bar{q}_V$ for $m_1$ steps and then a fixed law
$q_1 \in \QQ[U_1]$ forever traps those trajectories inside $\mathcal{C}$
($d \equiv 0$), forcing $e_1^{\hd}(M) \ge \eta_1 > 0$. Symmetrically,
$\PP[V_1] \ne \varnothing$ precludes $e_0^{\hd}(M) = e_1^{\hd}(M) = 0$ for every
finite $S$.

(3) Assume $\PP[T] \ne \varnothing$, $\QQ[T] \ne \varnothing$, and
$\QQ[U_1] = \PP[V_1] = \varnothing$. For the lower bound $S \ge 4$, suppose
$e_0^{\hd}(M) = e_1^{\hd}(M) = 0$. A closed communicating class
$\mathcal{C}_0 \subseteq R_U$ of $K_{\bar{p}_U}$ reachable from $R_0$ has
$d \equiv 0$ and is closed under all of $U \supseteq T$; it must satisfy
$\mathcal{C}_0 \cap R_V = \varnothing$, since otherwise reaching $\mathcal{C}_0$
at a fixed time under $\bar{q}_V$ and switching to any $q_T \in \QQ[T]$ would
trap positive probability in $\mathcal{C}_0$. Symmetrically, a closed class
$\mathcal{C}_1 \subseteq R_V$ of $K_{\bar{q}_V}$ gives a state with $d = 1$ outside
$R_U$. Furthermore, any $p_T \in \PP[T]$ and $q_T \in \QQ[T]$ move only on
$T \subseteq U \cap V$, so their reachable closed classes inside $R_U \cap R_V$
supply at least one $0$-labelled state and one $1$-labelled state in
$R_U \cap R_V$. These four subsets $(\mathcal{C}_0 \setminus R_V)$,
$(\mathcal{C}_1 \setminus R_U)$, $\{s \in R_U \cap R_V : d(s) = 0\}$, and
$\{s \in R_U \cap R_V : d(s) = 1\}$ are pairwise disjoint and nonempty, proving
$S \ge 4$.

For sufficiency at $S = 4$, construct a deterministic detector with two
absorbing states $0_{\mathrm{abs}}$ ($d = 0$), $1_{\mathrm{abs}}$ ($d = 1$) and
two tentative states $0_{\mathrm{tent}}$ ($d = 0$), $1_{\mathrm{tent}}$ ($d = 1$),
starting at $R_0 = 0_{\mathrm{tent}}$. From either tentative state, absorb at
$0_{\mathrm{abs}}$ on $U \setminus V$, absorb at $1_{\mathrm{abs}}$ on
$V \setminus U$, move to $0_{\mathrm{tent}}$ on $U_1 \setminus V_1$, move to
$1_{\mathrm{tent}}$ on $V_1 \setminus U_1$, and hold the current tentative state
on all other letters (note that $U_1, V_1 \subseteq T = U \cap V$, so the four
trigger sets are pairwise disjoint). Under $h = 0$ and any
$A_0 \in \mathcal{A}_0^{\ov}$, $1_{\mathrm{abs}}$ is unreachable because
$p(V \setminus U) = 0$ for all $p \in \PP$. Let $\mu_0$ be any subsequential
occupation limit from Lemma~\ref{lem:occupation} with stationary row laws
$\bar{p}_s \in \PP$. Because $\{0_{\mathrm{abs}}, 1_{\mathrm{abs}}\}$ has no
outgoing transitions, any tentative state $s \in \{0_{\mathrm{tent}}, 1_{\mathrm{tent}}\}$
with $\mu_0(s) > 0$ must have zero absorption flow
$\mu_0(s) \bar{p}_s(U \setminus V) = 0$, so $\bar{p}_s \in \PP[T]$ and
$\su(\bar{p}_s) \subseteq U_1$. In particular, if $\mu_0(0_{\mathrm{tent}}) > 0$
then $\bar{p}_{0_{\mathrm{tent}}}(V_1 \setminus U_1) = 0$ (no flow from
$0_{\mathrm{tent}}$ to $1_{\mathrm{tent}}$), while if $\mu_0(1_{\mathrm{tent}}) > 0$
then $\PP[V_1] = \varnothing$ forces
$\bar{p}_{1_{\mathrm{tent}}}(U_1 \setminus V_1) > 0$, contradicting stationary
balance at $1_{\mathrm{tent}}$. Thus $\mu_0(1_{\mathrm{tent}}) = 0$, giving
$e_0^{\ov}(M) = 0$, and symmetry gives $e_1^{\ov}(M) = 0$.
\end{proof}

\subsection{Word forcing and one-sided zero-error open axes}\label{subsec:open-axes}

Assume $C < \infty$ (so $\PP[T] \ne \varnothing$ and $\QQ[T] \ne \varnothing$)
and recall $W$ and $U_* = U(W)$ from \eqref{eq:W}. For every
$x \in U \setminus W$, negation of the condition in \eqref{eq:W} furnishes a
finite $k_x \ge 0$ with $q(x) \le k_x q(U^c)$ for all $q \in \QQ$; summing over
$x \in U \setminus W$ yields a constant $K_1 \in [0,\infty)$ such that
\begin{equation}\label{eq:leak}
q(U \setminus W) \le K_1\, q(U^c) \qquad \text{for all } q \in \QQ.
\end{equation}
Notice that $V_1 \subseteq W \subseteq T$: every $x \in V_1$ has $q(x) > 0 = k q(U^c)$
for some $q \in \QQ[T]$ (since $T \subseteq U$), while any $x \in U \setminus V$
has $q(x) = 0$ for all $q \in \QQ$ (failing $q(x) > 0 \cdot q(U^c)$). When $\QQ$
is a polytope $\co(V_{\QQ})$, every vertex $q \in V_{\QQ}$ with $q(U^c) = 0$
belongs to $\QQ[T]$ (supporting only $V_1$), whereas vertices with $q(U^c) > 0$
are finitely many and obey $q(x) \le (1/q(U^c)) q(U^c)$, so $W = V_1$.

\begin{lemma}[Backward sample-feedback word forcing]\label{lem:word}
Under hypothesis $h = 1$:
\begin{enumerate}
\item For every nonempty word $w = x_1 \cdots x_m \in W^m$ ($m \ge 1$) and every
$\epsilon > 0$, there exists a sample-feedback strategy
$A_1 \in \mathcal{A}_1^{\hd}$ under which $w$ appears as a consecutive block of
samples prior to any draw in $U^c$ with probability at least $(1 + \epsilon)^{-1}$.
\item Without the restriction of avoiding $U^c$, every nonempty word
$w \in V^m$ can be forced to appear as a consecutive block almost surely by an
i.i.d.\ strategy in $\mathcal{A}_1^{\hd}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), select laws $q_m, q_{m-1}, \dots, q_1 \in \QQ$ backwards by induction
on $i = m, \dots, 1$: given $a_{i+1},\dots,a_m > 0$, apply \eqref{eq:W} to
$x_i \in W$ with $k = m / (\epsilon \prod_{j > i} a_j) > 0$ to obtain
$q_i \in \QQ$ such that $a_i := q_i(x_i) > 0$ (strict positivity holds even if
$q_i(U^c) = 0$ because the inequality in \eqref{eq:W} is strict) and
\[
q_i(U^c) < \frac{\epsilon}{m}\, a_i \prod_{j > i} a_j.
\]
Run repeated attempts using only sample feedback: in each attempt, draw step
$i = 1, 2, \dots, m$ from $q_i$ as long as the draws match $x_1,\dots,x_{i-1}$;
declare success if all $m$ draws match $w$, declare failure and stop attempting
if any draw lands in $U^c$, and immediately restart from $i = 1$ at the first
mismatch landing in $U \setminus \{x_i\}$. In a single attempt, success has
probability $s = \prod_{i=1}^m a_i > 0$, while failure has probability
\[
p_{\mathrm{fail}} = \sum_{i=1}^m \left(\prod_{j < i} a_j\right) q_i(U^c)
\le \sum_{i=1}^m \frac{\epsilon}{m} s = \epsilon s.
\]
Because each attempt terminates in success or failure with probability at least
$s > 0$, termination occurs at a finite $(\mathcal{F}_n)$-stopping time almost
surely, and the probability of terminating in success is
$s / (s + p_{\mathrm{fail}}) \ge 1 / (1 + \epsilon)$. For (2), draw i.i.d.\ from
$\bar{q}_V$; consecutive disjoint length-$m$ blocks match $w \in V^m$
independently with probability $\prod_{i=1}^m \bar{q}_V(x_i) > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:axis}]
Assume $C < \infty$ and $\beta \in (0,1)$. We first prove the lower bounds in
\eqref{eq:axis-min} for $\star = \hd$ (which imply the same lower bounds for
$\star = \ov$ since $\U_S^{\ov} \subseteq \U_S^{\hd}$). Suppose an $S$-state
detector $M$ satisfies $e_0^{\hd}(M) = 0$ and $e_1^{\hd}(M) \le \beta < 1$.

Observe first a uniform word-selection principle. Let $p \in \PP$ (so
$\su(p) \subseteq U$), and let $\mathcal{C}_p \subseteq R_U$ be the union of all
closed communicating classes of $K_p$ reachable from $R_U$; by
Lemma~\ref{lem:closed-class}, $d \equiv 0$ on $\mathcal{C}_p$, and
$\mathcal{C}_p$ is closed under all letters of $\su(p)$. Because $[S]$ is finite,
under i.i.d.\ draws from $p$ the chain enters $\mathcal{C}_p$ almost surely from
every start $s \in R_U$, so for any $\epsilon \in (0,1)$ we may choose $m \ge 1$
such that $\sum_{s \in R_U} \Pr_{s,p}(R_m \notin \mathcal{C}_p) < \epsilon$.
Writing $\Pr_{s,p}(R_m \notin \mathcal{C}_p) = \sum_{w \in \su(p)^m} p(w)\, (1 - K_w(\mathcal{C}_p \mid s))$
where $K_{x_1\cdots x_m} = T_{x_1}\cdots T_{x_m}$ with $T_x(i,j) = K(j \mid i,x)$,
averaging over $w \sim p^{\otimes m}$ yields a \emph{single deterministic word}
$w \in \su(p)^m$ satisfying $K_w(\mathcal{C}_p \mid s) > 1 - \epsilon$
simultaneously for \emph{every} $s \in R_U$. When a hidden-state strategy in
$\mathcal{A}_1^{\hd}$ forces $w$ at an $(\mathcal{F}_n)$-stopping time $\tau$
from a pre-block state $R_{\tau - m}$ supported on $R_U$, condition on
each successful sample string through $\tau$. The stopping rule uses
only samples, so the last $m$ fresh detector coins still implement $K_w$
from the pre-block state. Averaging gives
$\Pr(R_{\tau} \in \mathcal{C}_p \mid \text{success at } \tau) > 1 - \epsilon$.

Now test the cases of \eqref{eq:axis-min}:
\begin{enumerate}
\item If $\QQ[U_*] \ne \varnothing$, then $U_* \ne \varnothing$; apply uniform
word selection to $p = \bar{p}_{U_*} \in \PP[W]$ to pick $w \in U_*^m \subseteq W^m$
driving every $s \in R_U$ into $\mathcal{C}_p$ ($d \equiv 0$, closed under
$U_*$) with probability $> 1 - \epsilon$. Under $h = 1$, force $w$ prior to
$U^c$ with probability $\ge (1+\epsilon)^{-1}$ via Lemma~\ref{lem:word}(1), and
upon completion at $\tau$ play a fixed law $q_* \in \QQ[U_*]$ forever. On success, up to and including step
$\tau - m$, all draws lay in $U$ (or $\tau - m = 0$), so $R_{\tau - m} \in R_U$
almost surely. On the event $R_\tau\in\mathcal C_p$, the inclusion
$\su(q_*)\subseteq U_*$ keeps $R_n \in \mathcal{C}_p$
for all $n \ge \tau$. Complete the strategy arbitrarily on failure. By Fatou's lemma,
$e_1^{\hd}(M) \ge (1 - \epsilon)/(1 + \epsilon)$ for every $\epsilon > 0$,
contradicting $e_1^{\hd}(M) < 1$.
\item Always $|R_U| \ge 2$: running any $q_T \in \QQ[T]$ from $R_0 \in R_U$
stays inside $R_U$, so $e_1^{\hd}(M) < 1$ requires at least one $1$-state in
$R_U$, while $\mathcal{C}_{\bar{p}_U} \subseteq R_U$ supplies at least one
$0$-state in $R_U$. If $S = 2$, then $R_U = [2] = \{s_0, s_1\}$ with $d(s_0) = 0$
and $d(s_1) = 1$, and $\{s_0\} = \mathcal{C}_{\bar{p}_U}$ is absorbing on all of
$U \supseteq T$. Picking a uniform word $w \in U_1^m \subseteq V^m$ for
$\bar{p}_{U_1} \in \PP[T]$ (driving $[2]$ into $\{s_0\}$ with probability
$> 1 - \epsilon$), forcing $w$ almost surely via Lemma~\ref{lem:word}(2), and
then playing $q_T \in \QQ[T]$ forever forces $e_1^{\hd}(M) \ge 1 - \epsilon \to 1$.
Thus $S \ge 3$ is always necessary when $C < \infty$.
\item Suppose finally that $\QQ[U_*] = \varnothing$, $\QQ[U_1] \ne \varnothing$,
$U_* \ne \varnothing$, and $S = 3$. Then $|R_U| \in \{2,3\}$. If $|R_U| = 3$
($R_U = [3]$), pick a uniform word $w \in U_1^m \subseteq V^m$ for
$\bar{p}_{U_1}$ driving all of $[3]$ into $\mathcal{C}_{\bar{p}_{U_1}}$ with
probability $> 1 - \epsilon$, force $w$ almost surely via Lemma~\ref{lem:word}(2)
(its pre-block state automatically lies in $[3] = R_U$), and lock
$\mathcal{C}_{\bar{p}_{U_1}}$ forever with a law in $\QQ[U_1]$, forcing
$e_1^{\hd}(M) = 1$. If $|R_U| = 2$, then $R_U = \{s_0, s_1\}$ has a sole
$0$-state $s_0$, which must be absorbing on all of $U \supseteq T$ (via
$\mathcal{C}_{\bar{p}_U}$) and is also the unique closed class of
$K_{\bar{p}_{U_*}}$ reachable from $R_U$; picking a uniform word
$w \in U_*^m \subseteq W^m$ for $\bar{p}_{U_*}$ driving $R_U$ into $\{s_0\}$,
forcing $w$ before $U^c$ via Lemma~\ref{lem:word}(1), and locking $\{s_0\}$
forever with $q_T \in \QQ[T]$ again forces $e_1^{\hd}(M) = 1$. Hence $S \ge 4$.
\end{enumerate}

For sufficiency in $\star = \ov$ (and hence $\star = \hd$), assume
$\QQ[U_*] = \varnothing$ and fix $\rho \in (0,1)$. Consider the $4$-state
detector on $\{0_{\mathrm{abs}}, 1_{\mathrm{abs}}, 0_{\mathrm{tent}}, 1_{\mathrm{tent}}\}$
with $R_0 = 1_{\mathrm{tent}}$, absorbing states $0_{\mathrm{abs}}$ ($d = 0$)
and $1_{\mathrm{abs}}$ ($d = 1$), $d(i_{\mathrm{tent}})=i$ and tentative transitions along the disjoint
partition $\X = U^c \sqcup (U \setminus W) \sqcup (W \setminus U_*) \sqcup U_*$
as follows.
\begin{equation}\label{eq:four-state-axis}
\begin{array}{@{}ll@{}}
\toprule
\text{Observed letter set} & \text{Transition from } \{0_{\mathrm{tent}}, 1_{\mathrm{tent}}\} \\
\midrule
U^c & \text{absorb at } 1_{\mathrm{abs}} \text{ with probability } 1 \\
U \setminus W & \text{absorb at } 0_{\mathrm{abs}} \text{ with probability } \rho\text{, else hold} \\
W \setminus U_* & \text{move to } 1_{\mathrm{tent}} \text{ with probability } 1 \\
U_* & \text{move to } 0_{\mathrm{tent}} \text{ with probability } \rho\text{, else hold} \\
\bottomrule
\end{array}
\end{equation}
Under $h = 0$, $p(U^c) = 0$ makes $1_{\mathrm{abs}}$ unreachable. In any
subsequential occupation limit $\mu_0$ (Lemma~\ref{lem:occupation}), any
tentative state $s$ with $\mu_0(s) > 0$ has zero outgoing absorption
$\mu_0(s) \rho \bar{p}_s(U \setminus W) = 0$, so $\bar{p}_s \in \PP[W]$ and
$\su(\bar{p}_s) \subseteq U_*$; hence $1_{\mathrm{tent}}$ receives zero flow
from $0_{\mathrm{tent}}$ while losing $\mu_0(1_{\mathrm{tent}})\rho$ to
$0_{\mathrm{tent}}$, forcing $\mu_0(1_{\mathrm{tent}}) = 0$ and
$e_0^{\ov}(M) = 0$.

Under $h = 1$, at each step $t \ge 1$ conditioned on $(X_1^{t-1}, R_0^{t-1})$,
the probability of absorbing into $0_{\mathrm{abs}}$ from a tentative state is
$\rho q_t(U \setminus W) \le \rho K_1 q_t(U^c)$ by \eqref{eq:leak}, which is
$\rho K_1$ times the conditional probability of absorbing into $1_{\mathrm{abs}}$.
Summing over $t = 1,\dots,n$ gives
$\Pr_{1,M,A_1}(R_n = 0_{\mathrm{abs}}) \le \rho K_1 \Pr_{1,M,A_1}(R_n = 1_{\mathrm{abs}}) \le \rho K_1$
for all $n$. Furthermore, if some $q \in \QQ$ had
$q(U^c \cup (W \setminus U_*)) = 0$, then \eqref{eq:leak} would also give
$q(U \setminus W) = 0$, forcing $q(U_*) = 1$ and contradicting
$\QQ[U_*] = \varnothing$; by compactness,
$\lambda := \min_{q \in \QQ} q(U^c \cup (W \setminus U_*)) > 0$. In any
subsequential occupation limit $\mu_1$ under $h = 1$, state $0_{\mathrm{tent}}$
exits at rate at least $\lambda$ and receives incoming flow at most $\rho$, so
$\mu_1(0_{\mathrm{tent}}) \le \rho / \lambda$ and
$e_1^{\ov}(M) \le \rho(K_1 + 1/\lambda) \le \beta$ for small $\rho > 0$.

When $U_* = \varnothing$, state $0_{\mathrm{tent}}$ is never entered from
$R_0 = 1_{\mathrm{tent}}$ in \eqref{eq:four-state-axis}, leaving a $3$-state
detector. Finally, when $\QQ[U_1] = \varnothing$, omit $1_{\mathrm{abs}}$ and
use the $3$-state detector $\{0_{\mathrm{abs}}, 0_{\mathrm{tent}}, 1_{\mathrm{tent}}\}$
with the same labels and start. From either tentative state it absorbs
at $0_{\mathrm{abs}}$ on
$U \setminus V$, moves to $1_{\mathrm{tent}}$ on $V \setminus U_1$, moves to
$0_{\mathrm{tent}}$ with probability $\rho$ on $U_1$, and holds otherwise. Under
$h = 0$, zero absorption forces any positive-mass tentative row into $\PP[T]$
($\su \subseteq U_1$), forcing $\mu_0(1_{\mathrm{tent}}) = 0$; under $h = 1$,
$0_{\mathrm{abs}}$ is unreachable ($q(U \setminus V) = 0$),
$\lambda_1 := \min_{q \in \QQ} q(V \setminus U_1) > 0$ by $\QQ[U_1] = \varnothing$,
and $\mu_1(0_{\mathrm{tent}}) \le \rho / \lambda_1 \le \beta$ for small $\rho > 0$.
\end{proof}

\subsection{Examples separating the infinite-comparison boundary regimes}\label{subsec:zero-examples}

Write a string such as $ab$ for the uniform distribution on $\{a,b\}$ and a
single letter $a$ for the point mass $\delta_a$.

\begin{example}[Boundary taxonomy for $C < \infty = \gamma$]\label{ex:zero-regimes}
\leavevmode
\begin{enumerate}
\item \emph{Two, three, and four states separated simultaneously:} Let
$\PP = \co\{ab, c\}$ and $\QQ = \co\{b, cd\}$ on $\X = \{a,b,c,d\}$. Here
$U = \{a,b,c\}$, $V = \{b,c,d\}$, $T = \{b,c\}$, $\PP[T] = \{c\}$ ($U_1 = \{c\}$),
and $\QQ[T] = \{b\}$ ($V_1 = \{b\}$), giving $b_0 = c_0 = 2$, $C = 4$, and
$\gamma = \infty$, while $W = V_1 = \{b\}$, $U_* = \varnothing$, and
$V_* = \varnothing$.
\begin{itemize}
\item At $S = 2$: $R_{\ov}^*(2) = 1/3$ with $\U_2^{\ov} = \{(1-\alpha)(1-\beta) \le 4\alpha\beta\}$
(attained via $F_0 = (0,1,0,2)$ and $G_0 = (2,0,1,0)$), whereas $R_{\hd}^*(2) = 0$
with $\U_2^{\hd} = (0,1]^2 \cup \{(0,1),(1,0)\}$.
\item At $S = 3$: $R_{\ov}^*(3) = R_{\hd}^*(3) = 0$ and
$\U_3^{\ov} = \U_3^{\hd} = [0,1]^2 \setminus \{(0,0)\}$ (both open axes are
attained, while $(0,0)$ is excluded).
\item At $S \ge 4$: $\U_S^{\ov} = \U_S^{\hd} = [0,1]^2$ (deterministic
attainment of $(0,0)$).
\end{itemize}
\item \emph{Curvature-induced asymmetry between the two open axes:} On
$\X = \{a,b,c\}$, fix $\PP = \{ab\}$ and compare the polytope
$\QQ_{\mathrm{poly}} = \co\{a, bc\}$ with the curved convex hull
$\QQ_{\mathrm{curv}} = \co\{q_s = (1 - s - s^2,\, s,\, s^2) : 0 \le s \le 1/4\}$.
Both pairs share identical support unions $U = T = U_1 = \{a,b\}$,
$V = \{a,b,c\}$, $V_1 = \{a\}$, and $\gamma=\infty$. In both, $b_0=2$ since the only law in $\QQ_\bullet[U]$ is $a$.
For $q=(1-t,t/2,t/2)$ in $\QQ_{\mathrm{poly}}$, the largest
$\min(q(a),q(b))$ is $1/3$, at $t=2/3$. For $\QQ_{\mathrm{curv}}$ the
largest such minimum is $1/4$, at $s=1/4$, since $q(b)\le1/4$ throughout
the hull. Thus $c_0$ is respectively $3/2$ and $2$, giving $C=3$ and
$C=4$. Since $\QQ_{\bullet}[U_1]=\{a\}\ne\varnothing$, neither pair
admits $(0,0)$ at any finite $S$. Because $V^c=\varnothing$, both satisfy
$W' = U_1 = \{a,b\}$, $V_* = \{a\}$, and $\PP[V_1] = \PP[V_*] = \varnothing$, so
the horizontal open axis $(0,1) \times \{0\}$ is attained at $S = 3$ for
\emph{both} pairs. For the vertical open axis $\{0\} \times (0,1)$:
\begin{itemize}
\item On $\QQ_{\mathrm{poly}}$, $W = V_1 = \{a\}$ gives $U_* = \varnothing$, so
$\{0\} \times (0,1)$ is attained at $S = 3$ and
$\U_S^{\star} = [0,1]^2 \setminus \{(0,0)\}$ for all $S \ge 3$.
The same axis conclusions hold if the polytope is replaced by
$\co\{q_0,q_{1/4}\}$. This segment retains $V,V_1$ and has $C=4$,
matching the curved class, since it contains the maximizing $q_{1/4}$.
Throughout the segment $q(b)=4q(c)$, so $b\notin W$.
\item On $\QQ_{\mathrm{curv}}$, $q_s(b)/q_s(U^c) = s/s^2 = 1/s \to \infty$ as
$s \downarrow 0$ enlarges $W$ to $\{a,b\}$, making $U_* = \{a,b\}$ and
$\QQ_{\mathrm{curv}}[U_*] = \{a\} \ne \varnothing$. Hence \emph{no} point of
$\{0\} \times (0,1)$ is attained at any finite $S$, yielding the asymmetric
attainable region
$\U_S^{\ov} = \U_S^{\hd} = (0,1]^2 \cup ((0,1] \times \{0\}) \cup \{(0,1)\}$
for every $S \ge 3$.
\end{itemize}
\item \emph{Four-state open-axis minimum:} On $\X = \{a,b,c,d,e,f\}$, let
$\PP = \co\{b, ac, de\}$ and $\QQ = \co\{a, bd, cf\}$. Here $U = \{a,b,c,d,e\}$,
$V = \{a,b,c,d,f\}$, $T = \{a,b,c,d\}$, $U_1 = \{a,b,c\}$,
$W = V_1 = \{a,b,d\}$, and $U_* = \{b\} \ne \varnothing$, while
$\QQ[U_1] = \{a\} \ne \varnothing$ and $\QQ[U_*] = \varnothing$. By
Theorems~\ref{thm:zero} and~\ref{thm:axis}, $(0,0) \notin \U_S^{\star}$ for all
finite $S$, whereas $(0,\beta)$ ($0 < \beta < 1$) requires at least $S = 4$
states (unavailable at $S = 3$, attained at $S = 4$).
\end{enumerate}
\end{example}

\section{Verification, reproducibility, and formalization scope}\label{sec:checks}

\raggedbottom
\subsection{Deterministic finite controls}\label{subsec:finite-controls}

A Python~3.12.3 suite runs the following finite controls. It uses the
standard library, exact fractions and integer cross-products. A floating
comparison in the reset search is followed by exact checks of the chosen
maximum.
\begin{enumerate}
\item \emph{Exhaustive three-state reset tables and unreset path check:} On the
three-letter model~\eqref{eq:mp-family} ($C = 3, \gamma = 4, D_{\ov}(3) = 12$),
all $3^9 = 19{,}683$ three-state deterministic transition tables perturbed by a
uniform reset of rate $\tau = 1/7$ across all $6$ nonconstant binary decision
maps ($118{,}098$ detector-output pairs) are evaluated exactly via directed
spanning-tree stationary weights against the $3^3 = 27$ pure stationary policies
from $\{p_0, p_{1/3}, p_1\}$. For each table and decision map let $a$ be the
largest stationary error under $h=0$ over these 27 policies and $b'$ the
stationary error under $h=1$ for the uniform law. Every such pair satisfies
$(1-a)(1-b') \le 12 a b'$ (maximum odds product $447552/142128=148/47$).
An unreset
randomized three-state path detector with $\delta$-scaled endpoints matches
$(1+\sqrt{12})^{-1} \approx 0.224009$ to within $10^{-5}$ under both middle-state
labels.
\item \emph{Reset removal and menu gain equations.} For the system
$g=Pg$, $g+(I-P)w=e$, the designated start of a four-state example
with an absorbing class and a period-two class gives gain $1/4$,
but a uniform start gives $5/16$. The suite tests resets approaching
the designated start for $\tau\in\{10^{-1},10^{-2},10^{-6}\}$.
To see the danger of a changing policy in Lemma~\ref{lem:reset}, take
$K_\tau=\bigl(\begin{smallmatrix}1-\tau^2&\tau^2\\0&1\end{smallmatrix}\bigr)$,
$e=(0,1)^\top$ and start at~$0$. For each fixed $\tau>0$ in this range,
the unreset Ces\`aro gain is $1$ and the Abel average with discount factor
$1-\tau$ is $\tau(1-\tau)/(1+\tau(1-\tau))<\tau$. At $K_0$ the
unreset gain is $0$. The suite also tests $126$ sparse unreset
detector/start configurations for $S\in\{2,3,4\}$ and $84$ discounted
mixture comparisons.
\item \emph{Hidden-state posterior tree and reversible Dirichlet energy.} For
$f=(2,5,1)$, $g=(1,1,2)$, the first menu is $\{p_0,p_1\}$ and the
second consists of the uniform law and $(1/4,1/2,1/4)$. With $S=3$,
$d_0=7/8$, $d_1=2$, $\delta=1/5$, $\kappa=3/2$, $\eta=1/24$, the two
runs start at states $3$ and $1$, respectively. The source chooses the
second menu entry if the conditional mass at its starting state exceeds
$49/50$. Among $242$ formal nodes through depth $4$, including null
histories, $7$ have positive boosts. The suite checks pathwise stochastic
domination $Y_n(E) \le Z_n(E)$ (under $h = 0$) and $Y_n(E) \ge Z_n(E)$ (under
$h = 1$), conditional drift $\eta(\text{scale}) Z_{n-1} L_h$, and the exact
Dirichlet-form identity in Lemma~\ref{lem:hidden}. Separately, with
$F=(1,3,0)/4$, $G=(0,0,2)/4$, two draws $cc$ reduce the mass of
state $1$ to at most $1/4$ in the binary labelling of
Proposition~\ref{prop:two-state-explicit}. At the next step switching
from $p_{1/3}$ to $p_0$ adds drift at least $1/192$, illustrating the
block argument in Theorem~\ref{thm:finite}(3).
\item \emph{Algebraic certificate for Proposition~\ref{prop:two-state-explicit}:}
A $7\times4\times5$ rational grid in $(u,z,k)$ checks
\eqref{eq:sos-slack}. After multiplying by $k$ and substituting
$\eta=1/(64k^2)$, both sides have degrees at most $(2,1,2)$ in these
variables, so interpolation suffices. A separate symbolic expansion
gives zero residual. Other checks cover
the $43/120 < (1+\sqrt{3})^{-1}$ bound at $k = 1$, the $3/7$ decision-feedback
error, the $7/360$ faster-rate ($\tilde{\eta} = 1/(8k^2)$) violation, the
pure-sort rank inversion at $\tau \in \{0, 1/7, 99/100\}$ in Example~\ref{ex:mp},
and five test scales on Example~\ref{ex:curved-two-state}.
\item \emph{Zero budgets and word forcing.} In Example~\ref{ex:zero-regimes}
the stationary vertex tests start at $1_{\mathrm{tent}}$ and use the deterministic
four-state rule in (1) and~\eqref{eq:four-state-axis} in (2) with
$\QQ_{\mathrm{poly}}$ and in (3). At $\rho=1/100$ the largest errors are
$(0,0)$, $(0,1/101)$ and $(0,1/101)$, respectively.
For the three-state horizontal-axis detector, restricting
the curved family to $s\in\{0,1/100,1/16,1/4\}$ gives $(1/101,0)$.
For the words $b^m$, $1\le m\le8$, the backward recursion
$s_i=(\epsilon/m)\prod_{j>i}s_j$ at $\epsilon=1/10$ gives a one-attempt
failure probability exactly $\epsilon$ times its success probability.
Thus success conditional on termination has probability $10/11$. This
checks a weak bound at equality. Lemma~\ref{lem:word}(1) uses strict
inequalities in selecting the laws.
\end{enumerate}
The universal conclusions rely on the arguments in
Sections~\ref{sec:converse}--\ref{sec:zero}.

\subsection{Statement-level relation to formalization artifacts}\label{subsec:formal-scope}

We compared the source of Google DeepMind's Lean~4 formalization
\cite{GoogleDeepMind2026MP} of \cite{ManagoliPrabhakaran2026} with our
observed experiment. We did not rebuild it or audit its axiom dependencies.
The namespace is \texttt{Papers.arxiv\_2605\_12063}.
In \texttt{Defs.lean} the definitions \texttt{IsHypothesisSet},
\texttt{Detector} and \texttt{AdvStrategy} correspond to the observed part
of Definition~\ref{def:models}. The definitions
\texttt{asymptoticErrorProb} and \texttt{minimaxRisk} describe the
observed risk in \eqref{eq:risk}.

The file \texttt{MainResults.lean} gives the observed bounds
$(1+\sqrt{\gamma^{S-1}})^{-1}\le R_{\ov}^*(S)\le
(1+\sqrt{C\gamma^{S-2}})^{-1}$ for $S\ge2$, together with weak-LFD equality.
The two-state result $R_{\ov}^*(2)=(1+\sqrt C)^{-1}$ is in
\texttt{TwoStateTight.lean}. The file \texttt{ExamplesNonIndicator.lean}
contains the constants $C=3<4=\gamma$ in Example~\ref{ex:mp}.

The package does not cover our matching observed converse for $S\ge3$,
the hidden model and Lemma~\ref{lem:hidden}, the asymmetric closure
and exact attainment results of Theorems~\ref{thm:risk}--\ref{thm:axis},
or Proposition~\ref{prop:two-state-explicit}. These require new proofs
in Lean.

\bibliographystyle{amsplain}
\bibliography{references}

@article{BergOrdentlichShayevitz2024,
  author  = {Berg, Tomer and Ordentlich, Or and Shayevitz, Ofer},
  title   = {Statistical inference with limited memory: A survey},
  journal = {IEEE Journal on Selected Areas in Information Theory},
  volume  = {5},
  year    = {2024},
  pages   = {623--644},
  note    = {Preprint \texttt{arXiv:2312.15225}}
}

@inproceedings{BergOrdentlichShayevitz2020,
  author    = {Berg, Tomer and Ordentlich, Or and Shayevitz, Ofer},
  title     = {Binary hypothesis testing with deterministic finite-memory decision rules},
  booktitle = {2020 IEEE International Symposium on Information Theory (ISIT)},
  publisher = {IEEE},
  year      = {2020},
  pages     = {1259--1264}
}

@article{BrandaoHarrowLeePeres2020,
  author  = {Brand{\~a}o, Fernando G. S. L. and Harrow, Aram W. and Lee, James R. and Peres, Yuval},
  title   = {Adversarial hypothesis testing and a quantum {S}tein's lemma for restricted measurements},
  journal = {IEEE Transactions on Information Theory},
  volume  = {66},
  number  = {8},
  year    = {2020},
  pages   = {5037--5054},
  note    = {Preprint \texttt{arXiv:1308.6702}}
}

@article{Cover1969,
  author  = {Cover, Thomas M.},
  title   = {Hypothesis testing with finite statistics},
  journal = {The Annals of Mathematical Statistics},
  volume  = {40},
  number  = {3},
  year    = {1969},
  pages   = {828--835}
}

@article{FuShen1996,
  author  = {Fu, Fang-Wei and Shen, Shi-Yi},
  title   = {Hypothesis testing for arbitrarily varying source},
  journal = {Acta Mathematica Sinica (New Series)},
  volume  = {12},
  number  = {1},
  year    = {1996},
  pages   = {33--39}
}

@misc{GoogleDeepMind2026MP,
  author       = {{Google DeepMind}},
  title        = {Formal {P}apers 2026: {L}ean 4 formalization of ``{M}emory {C}onstrained {A}dversarial {H}ypothesis {T}esting'' (\texttt{arXiv:2605.12063v2})},
  howpublished = {GitHub repository \texttt{google-deepmind/formal-papers-2026}, directory \texttt{arxiv/2605.12063}, commit \texttt{f9d1bd914e884d4f49573abc7aa3f2ba82fec413}},
  year         = {2026}
}

@article{HellmanCover1970,
  author  = {Hellman, Martin E. and Cover, Thomas M.},
  title   = {Learning with finite memory},
  journal = {The Annals of Mathematical Statistics},
  volume  = {41},
  number  = {3},
  year    = {1970},
  pages   = {765--782}
}

@article{HellmanCover1971,
  author  = {Hellman, Martin E. and Cover, Thomas M.},
  title   = {On memory saved by randomization},
  journal = {The Annals of Mathematical Statistics},
  volume  = {42},
  number  = {3},
  year    = {1971},
  pages   = {1075--1078}
}

@article{Huber1965,
  author  = {Huber, Peter J.},
  title   = {A robust version of the probability ratio test},
  journal = {The Annals of Mathematical Statistics},
  volume  = {36},
  number  = {6},
  year    = {1965},
  pages   = {1753--1758}
}

@article{HuberStrassen1973,
  author  = {Huber, Peter J. and Strassen, Volker},
  title   = {Minimax tests and the {N}eyman--{P}earson lemma for capacities},
  journal = {The Annals of Statistics},
  volume  = {1},
  number  = {2},
  year    = {1973},
  pages   = {251--263}
}

@article{Koplowitz1975,
  author  = {Koplowitz, Jack},
  title   = {Necessary and sufficient memory size for {$M$}-hypothesis testing},
  journal = {IEEE Transactions on Information Theory},
  volume  = {21},
  number  = {1},
  year    = {1975},
  pages   = {44--46}
}

@article{LakshmananChandrasekaran1979,
  author  = {Lakshmanan, K. B. and Chandrasekaran, B.},
  title   = {Compound hypothesis testing with finite memory},
  journal = {Information and Control},
  volume  = {40},
  number  = {2},
  year    = {1979},
  pages   = {223--233}
}

@misc{ManagoliPrabhakaran2026,
  author       = {Managoli, Malhar A. and Prabhakaran, Vinod M.},
  title        = {Memory constrained adversarial hypothesis testing},
  howpublished = {Preprint, \texttt{arXiv:2605.12063v2} [cs.IT], 12 November},
  year         = {2026}
}

@article{ShubertAnderson1973,
  author  = {Shubert, Bruno O. and Anderson, Calvin Marion},
  title   = {Testing a simple symmetric hypothesis by a finite-memory deterministic algorithm},
  journal = {IEEE Transactions on Information Theory},
  volume  = {19},
  number  = {5},
  year    = {1973},
  pages   = {644--647}
}

@article{Sion1958,
  author  = {Sion, Maurice},
  title   = {On general minimax theorems},
  journal = {Pacific Journal of Mathematics},
  volume  = {8},
  number  = {1},
  year    = {1958},
  pages   = {171--176}
}

@article{BenDavidBlais2023,
  author  = {Ben-David, Shalev and Blais, Eric},
  title   = {A new minimax theorem for randomized algorithms},
  journal = {Journal of the ACM},
  volume  = {70},
  number  = {6},
  year    = {2023},
  pages   = {1--58},
  note    = {\texttt{doi:10.1145/3626514}}
}

\end{document}